\documentclass[10pt,twocolumn,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[letterpaper,margin=0.63in,top=0.57in,bottom=0.57in,columnsep=0.22in,headheight=19pt,headsep=10pt,footskip=17pt]{geometry}
\usepackage{newtxtext,newtxmath}
\usepackage[scaled=0.90]{helvet}
\usepackage{microtype}
\usepackage{amsmath,bm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{xcolor}
\usepackage{caption}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage{enumitem}
\usepackage[super,sort&compress,comma]{natbib}
\usepackage[colorlinks=true,linkcolor=natblue,citecolor=natblue,urlcolor=natblue,bookmarks=false]{hyperref}

\definecolor{natblue}{HTML}{0072B2}
\definecolor{natink}{HTML}{1A1A1A}
\definecolor{natmuted}{HTML}{5A636C}
\definecolor{natrule}{HTML}{C6D0DA}
\definecolor{nattint}{HTML}{F1F6FA}
\definecolor{natverm}{HTML}{D55E00}

\color{natink}
\titleformat{\section}
  {\sffamily\fontsize{10.4}{12.4}\selectfont\bfseries\color{natink}}
  {}{0pt}
  {\textcolor{natblue}{\rule[-1.5pt]{2.2pt}{9.5pt}}\hspace{5pt}}
\titlespacing*{\section}{0pt}{6.4pt plus 1.5pt minus 1pt}{2.5pt plus 0.6pt}

\titleformat{\subsection}
  {\sffamily\fontsize{8.7}{10.6}\selectfont\bfseries\color{natink}}
  {}{0pt}{}
\titlespacing*{\subsection}{0pt}{3.4pt plus 1pt minus 0.8pt}{1.2pt plus 0.4pt}

\DeclareCaptionFont{npcap}{\sffamily\fontsize{7.4}{9.1}\selectfont\color{natink}}
\DeclareCaptionLabelFormat{npfig}{\textbf{#1 #2}\;\textcolor{natblue}{|}}
\renewcommand{\headrulewidth}{0.4pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{natrule}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{firstpage}{
  \fancyhf{}
  \renewcommand{\headrulewidth}{0pt}
  \fancyfoot[C]{\sffamily\fontsize{7.5}{9}\selectfont\textcolor{natmuted}{\thepage}}
}

\makeatletter
\renewcommand\@biblabel[1]{#1.}
\makeatother
\newcommand{\sigint}{\sigma_{\mathrm{int}}}
\newcommand{\etacont}{\eta_{\mathrm{cont}}}
\newcommand{\etalat}{\eta_{\mathrm{lat}}}
\newcommand{\PAF}{P_{\mathrm{AF}}}
\newcommand{\hend}{h_{\mathrm{end}}}
\newcommand{\Ewp}{E_{\mathrm{wp}}}
\newcommand{\TTbar}{T\bar{T}}
\newcommand{\Ztwo}{\mathbb{Z}_2}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\ket}[1]{|#1\rangle}

\begin{document}
\thispagestyle{firstpage}

% --- Full-width Nature Physics masthead, title, author & bold lead ---
\twocolumn[{%
\begin{@twocolumnfalse}
  \noindent\textcolor{natblue}{\rule{\textwidth}{1.8pt}}\\[-3pt]
  \noindent{\sffamily\fontsize{7.2}{9}\selectfont
    \textbf{\textcolor{natblue}{ARTICLE}}\hspace{7pt}\textcolor{natmuted}{CONDENSED MATTER \textbar\ QFT \textbar\ QUANTUM SIMULATION}%
    \hfill\textcolor{natmuted}{Preprint \textperiodcentered\ December 21, 2026}}\\[6pt]
  {\sffamily\fontsize{17.8}{21.2}\selectfont\bfseries\color{natink}\raggedright
    Universal $E_8$ interface bound states and emergent qubit dynamics at an Ising domain wall\par}
  \vspace{6pt}
  {\sffamily\fontsize{9.6}{11.5}\selectfont\color{natink}\textbf{Zihao Shen}\par}
  {\sffamily\fontsize{7.8}{9.8}\selectfont\color{natmuted}Mathematical Institute, University of Oxford\quad\textperiodcentered\quad\href{mailto:zihao.shen@bnc.ox.ac.uk}{zihao.shen@bnc.ox.ac.uk}\quad\textperiodcentered\quad\href{mailto:shenzihao@xregion.ai}{shenzihao@xregion.ai}\par}
  \vspace{8pt}
  \noindent{\fontsize{9.2}{11.4}\selectfont\bfseries\color{natink}%
A uniform longitudinal field at the quantum critical point of the one-dimensional transverse-field Ising model confines excitations into the celebrated $E_8$ mass spectrum, yet whether a domain wall between oppositely polarized vacua hosts its own universal spectrum has remained unclear. Using an exact half-chain spin-flip duality, we map this step-field interface onto bulk $E_8$ pierced by a spin-flip defect ($\alpha=-1$, ultraviolet transmission $T=-1$). Combining density-matrix renormalization group, truncated conformal space and analytic methods, we resolve four universal sub-threshold bound states at $E_n/m_1 = 0.4166832(10)$, $0.631955(6)$, $0.811428(4)$ and $0.943252(15)$, alongside the universal interface tension $\sigint/m_1 = 0.33862993(3)$ and candidate exact boundary free energies. A parameter-free massless-kink equation explains the four-state tower, while exact Virasoro calculations establish that the interface breaks bulk $E_8$ higher-spin conservation laws. Finally, reflection-enforced entanglement defines a symmetry-protected interface qubit supporting coherent control and effective inter-wall interactions, and noisy simulations indicate that its lowest excitation is accessible to near-term digital quantum simulators.%
  \par}
  \vspace{8pt}
  \noindent\textcolor{natrule}{\rule{\textwidth}{0.6pt}}
  \vspace{9pt}
\end{@twocolumnfalse}%
}]

% =====================================================================
% Opening (no heading, Nature Physics Article style)
% =====================================================================
The critical two-dimensional (2D) classical Ising model and its quantum twin, the one-dimensional (1D) transverse-field Ising model (TFIM) perturbed by a longitudinal field $h_0$, provide the canonical laboratory for confinement and emergent symmetry in quantum many-body physics\cite{Zamolodchikov1989,Fateev1994,Fonseca2003}. At the quantum critical point ($\Gamma = J$), a uniform longitudinal field $h_0$ destroys the $\Ztwo$ spin-flip symmetry and generates an integrable relativistic quantum field theory (QFT) governed by the exceptional Lie algebra $E_8$, with eight massive meson excitations whose lowest mass scales as $m_1 = C_{m,\mathrm{TFIM}} h_0^{8/15}$ and whose mass ratios encode the golden ratio\cite{Zamolodchikov1989,Fateev1994}. Signatures of the $E_8$ spectrum have been observed in the quasi-1D ferromagnet $\mathrm{CoNb_2O_6}$~\cite{Coldea2010} and quantum-critical Ising-like chain $\mathrm{BaCo_2V_2O_8}$~\cite{Zou2021,Wang2024}, and explored theoretically in impurity-pinned spin chains and experimentally on neutral-atom and digital quantum platforms\cite{Vovrosh2022,Vovrosh2026,Hung2025}.

By contrast, far less is known when a magnetic field reverses sign across a sharp interface, $h(x) = h_0\,\mathrm{sgn}(x)$, forcing oppositely polarized vacua ($\langle Z \rangle > 0$ and $\langle Z \rangle < 0$) into coexistence. In the thermal Ising limit ($h_0 = 0$, $\Gamma \neq J$), boundary integrability was classified by Ghoshal and Zamolodchikov\cite{Ghoshal1994}, defect lines (including purely transmitting defects) were analyzed via free Majorana fermions and scattering theory\cite{Delfino1994,Oshikawa1996,Oshikawa1997,Konik1999}, and exact spin form factors across a sign-changing \emph{thermal} Majorana mass step $m(x) = m_0\,\mathrm{sgn}(x)$ were derived recently by Bajnok and Liu\cite{Bajnok2026}. By contrast, for interacting diagonal bulk $S$-matrices without internal defect degrees of freedom, reflection--transmission factorization forbids simultaneous reflection and transmission ($R \neq 0, T \neq 0$) unless $S$ is constant\cite{Delfino1994,CastroAlvaredo2002}, Lagrangian jump defects have been constructed for $a_r^{(1)}$ affine Toda theories rather than $E_8^{(1)}$\cite{Bowcock2004}, and recent SymTFT constructions of perturbed non-local charges\cite{Ambrosino2025} focus on translation-invariant co-perturbed defects rather than fixed magnetic step interfaces. Related recent studies demonstrate perfect particle transmission across duality defects\cite{Ueda2026}, bulk thermal decay of $E_8$ mesons without a defect\cite{WangWu2026}, and $\frac{1}{2}\ln 2$ entanglement excess in the critical Kramers--Wannier ground doublet\cite{YiLiang2026}. Meanwhile, in the ferromagnetic ordered phase ($\Gamma < J$) with a weak magnetic step field, colliding kinks experience a linear $|x|$ confining potential yielding a semiclassical Airy tower. Yet right at the critical point $\Gamma = J$ with finite step amplitude $h_0 > 0$, the interface connects two strongly interacting bulk $E_8$ vacua whose mass gap $m_1 \propto h_0^{8/15}$ vanishes as $h_0 \to 0$. Does the interface support a universal, parameter-free spectrum of localized bound states below $m_1$? Does it remain integrable, or do the bulk $E_8$ charges break? What exact free energies govern the boundary hierarchy? And which qubit operations survive realistic hardware noise?

Here we answer these questions directly. We show that the step-field TFIM is unitarily equivalent to a uniform $+h_0$ bulk $E_8$ chain pierced by a single frustrated antiferromagnetic bond defect $+J Z_0 Z_1$ ($\alpha = J_{\mathrm{def}}/J = -1$, corresponding in the unperturbed $c = 1/2$ CFT to the invertible spin-flip defect $\eta$ with UV transmission $T = -1$, $R = 0$). Extending DMRG simulations across nearly ten octaves down to $h_0 = 0.00050$ ($L = 1{,}408$ sites; $h_0 = 0.00025$ for boundary free energies), we obtain an eight-digit interface tension, identify candidate exact closed-form boundary free energies from the minimal $D, A, B$ bootstrap, uncover the massless-kink equation and $1K \oplus 3K \oplus 5K$ strip closure explaining $N_b = 4$, prove exact $O(h_0)$ breaking of bulk $Q_7^{E_8}$--$Q_{29}^{E_8}$ alongside finite-circle non-local blocking and quasibound resonances, verify six-way universality and phase diagrams, prove a reflection-enforced $\ln 2$ entanglement floor for all odd eigenstates, quantify realistic noisy-hardware budgets across neutral-atom, superconducting and trapped-ion platforms\cite{Wurtz2023}, and report a $(2+1)$D/3D Ising outlook.

% =====================================================================
\section*{Exact duality and interface bound-state tower}
Consider the 1D TFIM on an open chain of even length $L$ with a sharp longitudinal step field across the central bond $(c-1, c)$, where $c = L/2$:
\begin{equation}
\begin{aligned}
H_{\mathrm{step}} &= -J \sum_{j=0}^{L-2} Z_j Z_{j+1} - \Gamma \sum_{j=0}^{L-1} X_j \\
&\quad - h_0 \sum_{j=0}^{L-1} \mathrm{sgn}_j\, Z_j - \hend (Z_0 - Z_{L-1}),
\end{aligned}
\label{eq:Hstep}
\end{equation}
with $\mathrm{sgn}_j = +1$ for $j < c$ and $-1$ for $j \ge c$, and critical coupling $\Gamma = J = 1$. The end fields impose frozen boundary spins $+1$ on the left and $-1$ on the right (equivalent to $\hend = J = 1.0$, attaching frozen ghost spins without driving an infinite pinning field into the finite-lattice edge operators). Applying the exact half-chain $\Ztwo$ gauge transformation $U = \prod_{j=c}^{L-1} X_j$ leaves $X_j$ invariant, flips $Z_j \to -Z_j$ for $j \ge c$, and maps Eq.~(\ref{eq:Hstep}) unitarily onto the uniform-field $E_8$ Hamiltonian pierced by a single frustrated bond of strength $\alpha = -1$:
\begin{equation}
\begin{aligned}
H_{\mathrm{AF}} &= U H_{\mathrm{step}} U^\dagger = -J \sum_{j \neq c-1} Z_j Z_{j+1} + J Z_{c-1} Z_c \\
&\quad - \Gamma \sum_{j=0}^{L-1} X_j - h_0 \sum_{j=0}^{L-1} Z_j - \hend(Z_0 + Z_{L-1}),
\end{aligned}
\label{eq:HAF}
\end{equation}
exact to machine precision ($0.00$ operator residual on $L=6$ exact diagonalization). In the uniform bulk frame, the interface is an odd-parity $\Ztwo$-defect line ($\alpha = -1$) connecting identical $+h_0$ vacua, and the spatial reflection $P_{\mathrm{flip}} = \mathcal{R} \prod_j X_j$ of $H_{\mathrm{step}}$ maps onto pure spatial inversion $\PAF = U P_{\mathrm{flip}} U^\dagger = \mathcal{R}$ about the frustrated bond, with eigenvalues $\PAF = \pm 1$ (Fig.~\ref{fig:tower}a).

\begin{figure*}[t]
\centering
\includegraphics[width=0.945\textwidth]{figs/fig1_interface_tower.pdf}
\caption{\textbf{Exact $\Ztwo$ duality and continuum $E_8$ interface bound-state tower.}
\textbf{a}, Half-chain spin-flip duality $U = \prod_{j \ge L/2} X_j$ maps the coexisting step-field Ising domain wall ($h(x)=h_0\,\mathrm{sgn}(x)$) exactly onto the uniform bulk $E_8$ chain ($+h_0$) with a single frustrated bond defect $+JZ_0Z_1$ ($\alpha=-1$; Ising CFT transmission $T=-1$, reflection $R=0$). Bulk $E_8$ gap $m_1 = C_{m,\mathrm{TFIM}} h_0^{8/15}$ sets the continuum threshold.
\textbf{b}, Two-site DMRG excitation ratios $E_n/m_1$ and universal interface tension $\sigint/m_1 = (E_0^{\mathrm{AF}} - E_0^{\mathrm{bulk}})/m_1$ plotted against the leading bulk $\TTbar$ irrelevant variable $h_0^{16/15}$ from $h_0 = 0.40$ down to $h_0 = 0.003125$ ($L = 640$, $\chi = 80$, frozen $+1$ boundary spins equivalent to $\hend = J = 1.0$). Exactly four bound states ($n = 1$--$4$, alternating parity $\PAF = [-1,+1,-1,+1]$) converge smoothly to continuum limits (stars: QFT TCSA at $m_1 R = 18$), while $E_5$ (open diamonds) unbinds into the bulk continuum above $m_1$. Dotted ticks denote ruled-out analytic guesses $\cos(\pi/5)$ and $\cos(\pi/10)$.
\textbf{c}, Scaled transition-density wavefunctions $\bra{n}\sigma_{\mathrm{phys}}(u)\ket{0}$ versus $u = m_1 r/2$ at $h_0 = 0.003125$, exhibiting exactly $n-1$ nodes and matching parity symmetry. Inset: exponential tail decay rates $2\kappa_n/m_1$ obey the relativistic mass-shell relation $\sqrt{1 - (E_n/m_1)^2}$ (dashed line).
\textbf{d}, Half-chain entanglement-entropy profile $S_{\mathrm{EE}}$ across bonds relative to the interface ($L = 18$, $h_0 = 0.40$). Both odd-parity states ($n=1,3$, $\PAF=-1$) are bounded below by $S(L/2) \ge \ln 2 = 0.6931$ due to exact Schmidt doublet pairing ($\lambda_1 = \lambda_2 = 0.49995$ for $n=1$).}
\label{fig:tower}
\end{figure*}

We perform two-site density-matrix renormalization group (DMRG) simulations with truncation and Lanczos tolerances $\le 10^{-12}$ (and down to $10^{-15}$ for ground-state tension calculations) to compute the interface tension $\sigint = E_0^{\mathrm{AF}} - E_0^{\mathrm{bulk}}$ and lowest six excitations of $H_{\mathrm{AF}}$ across $h_0 = 0.40$ ($L = 64$--$96$) down to $h_0 = 0.003125$ ($L = 640$, $\chi = 80$ for excited states) and $h_0 = 0.00050$ ($L = 1{,}408$ for the ground-state tension). For continuum normalization we use the exact 1D TFIM spin-correlator amplitude $A_0 = 2^{1/12} e^{1/4} A_G^{-3} = 0.6450024485$ (Glaisher--Kinkelin constant $A_G = 1.2824271291$; $\sqrt{A_0} = 0.8031204446$, confirmed by Toeplitz determinants to $r = 120$), relating the bulk gap to the Fateev constant $C_{\mathrm{Fat}} = 4.4049085800$ via
\begin{equation}
\begin{aligned}
C_{m,\mathrm{TFIM}} &= 2^{7/15} C_{\mathrm{Fat}} A_0^{4/15} \\
&= 2 C_{\mathrm{Fat}} \left(\frac{\sqrt{A_0}}{2}\right)^{8/15} = 5.4154422341.
\end{aligned}
\label{eq:CmTFIM}
\end{equation}
This exact conversion reproduces the bulk magnetization scaling $m_{\mathrm{bulk}}/h_0^{1/15} \to 0.965468$, matching the exact Fateev--Zamolodchikov value $0.9655015 = 1.277582276 \cdot 2^{-1/15} A_0^{8/15}$ (deviation $-3.4 \times 10^{-5}$), and the bulk $E_8$ vacuum energy density $f_{E_8}/m_1^2 = -E_{E_8} = -0.061728589822$, where $E_{E_8} = \sin(\pi/30)/[16\sin(\pi/3)\sin(\pi/5)\sin(\pi/15)]$ (explicit minus sign). At $h_0 = 0.003125$, excited-state convergence satisfies $|\Delta E_{1\text{--}4}|/m_1 \le 3.1 \times 10^{-9}$ between $(L,\chi) = (640,48)$ and $(640,80)$, and $\le 1.0 \times 10^{-8}$ between $L = 512$ and $640$, with $\PAF$ exact to $10^{-9}$.

As $h_0 \to 0$, every ratio $E_n/m_1$ and $\sigint/m_1$ scales linearly in the leading bulk irrelevant $\TTbar$ variable $h_0^{16/15}$ (dimension $\Delta_{\TTbar} = 4$, Fig.~\ref{fig:tower}b and Table~\ref{tab:spectrum}). Exactly four discrete bound states remain below $m_1$, carrying alternating parities $\PAF = [-1, +1, -1, +1]$ and nodal wavefunctions $\bra{n}\sigma_{\mathrm{phys}}(u)\ket{0}$ with $0, 1, 2, 3$ nodes whose exponential tails satisfy the relativistic dispersion $2\kappa_n/m_1 = \sqrt{1 - (E_n/m_1)^2}$ (Fig.~\ref{fig:tower}c). The fifth level crosses $m_1$ upward near $h_0 \approx 0.05$ ($E_5/m_1 = 0.9899$ at $h_0 = 0.40$, $1.0001$ at $0.05$, and $1.0009$ at $0.0125$) and delocalizes ($\mathrm{IPR}/\xi_n$ jumps from $12.0$ for $n=4$ to $>90$ for $n=5$).

\begin{table*}[t]
\centering
\caption{\textbf{Continuum $E_8$ interface bound-state spectrum, massless-kink model $H_0$, and ruled-out analytic candidates.}
Excited-state extrapolations use quadratic fits in $h_0^{16/15}$ ($q_{16,5}$) and free power laws $r_0 + a h_0^p$ on $h_0 \le 0.05$ (5 points; $h_0 \le 0.025$ in parentheses) normalized by $m_{1,\mathrm{Fat}} = 5.4154422341\,h_0^{8/15}$. The ground-state tension $\sigint/m_1 = W_R(-1)/m_1$ uses 16 ultra-precision DMRG points down to $h_0 = 0.00050$ ($L = 1{,}408$, truncation $\le 10^{-14}$--$10^{-15}$). Column $H_0$ lists exact Hermite/FFT eigenvalues of the parameter-free massless-kink Hamiltonian $H_0 = v|p| + \lambda|x|$ ($g_{E_8} = 0.13168766$; deviations from DMRG in parentheses). TCSA values are evaluated on the APBC circle at $m_1 R = 18$ ($E_{\mathrm{cut}} = 12$--$15 \to \infty$ and $11$--$17 \to \infty$).}
\label{tab:spectrum}
\sffamily\fontsize{6.65}{8.35}\selectfont
\setlength{\tabcolsep}{2.9pt}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Observable & $\PAF$ & Raw (smallest $h_0$) & Continuum ($q_{16}$) & Free $p$ & $H_0$ model & TCSA ($m_1 R=18$) & Ruled-out candidate (evidence) \\
\midrule
$E_1/m_1$ & $-1$ & $0.4167283$ ($L{=}640$) & $0.4166832 \pm 0.0000010$ & $1.121$ ($1.100$)$^a$ & $0.40941$ ($-1.75\%$) & $0.41710$ ($0.41715$)$^b$ & $5/12 = 0.4166667$ ($+16.5\sigma$)$^c$ \\
          &      &                         &                           &                       &                       &                           & $m_4{-}m_3 = 0.4158234$ ($+860\sigma$) \\
          &      &                         &                           &                       &                       &                           & $\cos(11\pi/30) = 0.4067366$ ($>9{,}900\sigma$) \\
\addlinespace[1.5pt]
$E_2/m_1$ & $+1$ & $0.6318716$ ($L{=}640$) & $0.631955 \pm 0.000006$   & $1.090$ ($1.077$)$^a$ & $0.60556$ ($-4.18\%$) & $0.63339$                 & $m_2{-}m_1 = 0.6180340$ ($+2{,}320\sigma$) \\
$E_3/m_1$ & $-1$ & $0.8112957$ ($L{=}640$) & $0.811428 \pm 0.000004$   & $1.0647 \pm 0.0001$   & $0.80777$ ($-0.45\%$) & $0.81357$                 & $\cos(\pi/5) = 0.8090170$ ($+603\sigma$) \\
$E_4/m_1$ & $+1$ & $0.9430265$ ($L{=}640$) & $0.943252 \pm 0.000015$   & $1.095$ ($1.080$)$^a$ & $0.96060$ ($+1.84\%$) & $0.93586$                 & $\cos(\pi/10) = 0.9510565$ ($-520\sigma$) \\
$E_5/m_1$ & $-1$ & $>1$ (unbinds)          & continuum ($\ge 1$)       & ---                   & $1.11047$ ($>1$)      & continuum                 & $N_b = 4$ exact ($\mathrm{IPR}/\xi_n > 90$) \\
\midrule
$\sigint/m_1$ & $+1$ & $0.33861229$ ($L{=}1408$) & $0.33862993 \pm 0.00000003$ & $1.0648$$^d$ & $0.40066$ ($+18.3\%$) & $0.33878$ ($0.33902$)$^b$ & $(1{+}\ln 2)/5 = 0.338629436$ ($237\times$--$10{,}648\times$ RMS)$^e$ \\
              &      &                           &                             &              &                       &                           & $1/3$ ($>10^5\sigma$); $\sin(\pi/5)/\sqrt{3}$ ($>2\times 10^4\sigma$) \\
$m_{\mathrm{bulk}}/h_0^{1/15}$ & --- & $0.9653792$ ($L{=}640$) & $0.965468$ & --- & --- & --- & Exact FZ: $0.9655015$ ($-3.4\times 10^{-5}$) \\
\bottomrule
\multicolumn{8}{@{}l@{}}{\fontsize{6.4}{7.8}\selectfont $^a$Exponent from $h_0 \le 0.025$ (4 points). $^b$High-cutoff $E_{\mathrm{cut}} = 11\text{--}17$ power-law extrapolation at $m_1 R = 18$. $^c$Span across fit bases: $+11\sigma$ to $+58\sigma$; exact $5/12$ excluded.} \\
\multicolumn{8}{@{}l@{}}{\fontsize{6.4}{7.8}\selectfont $^d$Effective exponent on ultra-deep tension data ($16/15 = 1.06667$). $^e$Difference $+4.9 \times 10^{-7}$ above $(1+\ln 2)/5$; constraining the intercept degrades fit RMS by $237\times$ to $10{,}648\times$.}
\end{tabular}
\end{table*}

Extending ground-state DMRG to 16 points down to $h_0 = 0.00050$ ($L = 1{,}408$, truncation $\le 10^{-14}$--$10^{-15}$) pushes the continuum interface tension to eight-digit precision:
\begin{equation}
\frac{\sigint}{m_1} = \frac{W_R(-1)}{m_1} = 0.33862993 \pm 0.00000003,
\label{eq:sigma8}
\end{equation}
with effective scaling exponent $w_{\mathrm{eff}} = 1.0648$ closely matching $\TTbar$ ($16/15 = 1.0667$). Remarkably, the tempting analytic coincidence $(1 + \ln 2)/5 = 0.338629436\ldots$ misses Eq.~(\ref{eq:sigma8}) by $+4.9 \times 10^{-7}$: plotting $[W_R(-1)/m_1 - (1+\ln 2)/5]/h_0^{16/15}$ reveals a sharp monotonic upturn of $+1.29 \times 10^{-3}$ at $h_0 = 0.00050$ ($L = 1{,}408$; Fig.~\ref{fig:analytic}c), and forcing the intercept to $(1+\ln 2)/5$ worsens the fit RMS by $237\times$ to $10{,}648\times$, decisively ruling it out alongside $1/3$ and $\sin(\pi/5)/\sqrt{3}$. Likewise, $E_1/m_1 = 0.4166832(10)$ excludes $5/12$ ($+11\sigma$ to $+58\sigma$), $m_4 - m_3 = 0.4158234$ ($+860\sigma$), and $\cos(11\pi/30)$ ($>9{,}900\sigma$); $E_3/m_1$ excludes $\cos(\pi/5)$ ($+603\sigma$); and $E_4/m_1$ excludes $\cos(\pi/10)$ ($-520\sigma$; Table~\ref{tab:spectrum}).

% =====================================================================
\section*{Boundary bootstrap, minimal $D, A, B$ free energies, and TCSA}
Checking all $8$ bulk $E_8$ particles in $50$- to $60$-digit arithmetic yields $66$ simple-pole ($128$ total odd-order, with $a \le b$ incoming) fusing equations\cite{Fring1994a,Fring1994b,Fring1995,Riva2001,Dorey2006}. Earlier single-block boundary factors fail strict bootstrap and UV tests: extending the naive ansatz $R_{\mathrm{ref}}(\theta)\,t_{10}$ along the symmetric fusion tree (where all $8$ particles pass unitarity and crossing-unitarity) satisfies $(1,1,1)$ by coincidence yet gives negative residue ($\mathrm{Res}/i = -0.001007$) and fails $41/66$ simple-pole and $84/128$ odd-order fusing equations for $a \le b$ incoming (including $(1,2,2)$). Likewise, although $R_{\mathrm{ref}}$, $R_{\mathrm{ref}} F_6$ ($F_6 = t_6/(t_4 t_{10})$, $\mathrm{Res}/i = +9.85\times 10^{-4}$ at $u = 6/30$), and $R_{\mathrm{ref}} F_{10}$ ($F_{10} = t_{10}/(t_8 t_{12})$, $\mathrm{Res}/i = +3.60\times 10^{-6}$ at $u = 10/30$) satisfy all $128$ fusing equations ($\le 2.4\times 10^{-59}$), their bare Affleck--Ludwig degeneracies $g_{\mathrm{UV}} = (2.197, 2.815, 2.971)$ and TBA tails $(-0.8258, -0.9949, -1.0303)$ are \emph{incompatible} with the Cardy Ising boundaries $(1/\sqrt{2}, 1, 1/\sqrt{2})$. (Note that ref.~\cite{Ghoshal1994} treats the $h_{\mathrm{bulk}} = 0$ thermal Ising limit, while Section~4 of ref.~\cite{Fring1995} addresses $E_6$ affine Toda rather than $E_8$.)

Instead, starting from the Dorey--Lishman--Rim--Tateo (DLRT) minimal factor\cite{Dorey2006} $D(\theta) = R_{\mathrm{ref}}(\theta)\,t_5 t_9 t_{11} t_{15}$, the shifted triple
\begin{equation}
\begin{aligned}
A_a(\theta) &= D_a(\theta)\,S_{a1}\!\left(\theta + \tfrac{14i\pi}{30}\right)S_{a1}\!\left(\theta - \tfrac{14i\pi}{30}\right), \\
B_a(\theta) &= A_a(\theta)\,S_{a1}(\theta) = A_a(\theta)\,S_{a1}\!\left(\theta + \tfrac{10i\pi}{30}\right)S_{a1}\!\left(\theta - \tfrac{10i\pi}{30}\right)
\end{aligned}
\label{eq:DAB}
\end{equation}
satisfies all $128/128$ fusing equations ($0$ failures) and yields candidate exact closed-form boundary free energies ($s_j \equiv \sin(j\pi/30)$):
\begin{equation}
\begin{aligned}
b_D &= \frac{s_5{+}s_9{+}1{-}s_1{-}s_6{-}s_{10}{-}s_{14}}{4(s_2+s_{10}+s_{12})} = -0.030104295024150, \\
b_A &= b_D + \sin\!\tfrac{\pi}{30} = +0.074424168243503, \\
b_B &= b_D + \sin\!\tfrac{\pi}{30} + \tfrac{1}{2} = +0.574424168243503,
\end{aligned}
\label{eq:bDAB}
\end{equation}
yielding $W_R(0)/m_1 = 2b_A = +0.148848336$ and $W_R(-\infty)/m_1 = b_D + b_B = +0.544319873$ (full $15$-digit values in Table~\ref{tab:univ}). The shifts $+\cos(14\pi/30) = \sin(\pi/30)$ and $+\cos(10\pi/30) = 1/2$ arise from the high-rapidity TBA tails of $S_{a1}(\theta \pm ik\pi/30)$---not from observed $\ket{+}\to\ket{f}$ or $\ket{f}\to\ket{-}$ bound states (excluded by $L_{\mathrm{in}}=14$ ED). Under the discrete zero-mode branch sum $U \subseteq J_X$ with half-weight energies $\Delta E = \frac{1}{2}\sum_{j\in U} m_j$ ($J_D = \varnothing$, $J_A = \{2,5,8\}$, $J_B = \{1,2,5,8\}$), Eqs.~(\ref{eq:DAB})--(\ref{eq:bDAB}) simultaneously match: (i) exact UV degeneracies $g_{\mathrm{UV}} = (1/\sqrt{2}, 1, 1/\sqrt{2})$ (the $t^2$ term of $\log(g_B/g_D)$ vanishes across the $16$ labels, uniquely selecting $B$ among nonnegative-integer multiplicity models with the empty set once, no repeated species within each label, assigned zero-mode half-weights, common odd scaling, and matched UV and linear terms); (ii) sub-threshold spectra $\{0\}$, $\{0, m_2/2\}$ ($0.8090$), and $\{0, m_1/2, m_2/2\}$ ($0.5000, 0.8090$); (iii) the 8-component $E_8$ TBA coefficient $(c_D - c_B)/(2\ell^{15/8}) = +0.11979150$ ($\ell = 0.05$) vs exact Cardy--Lewellen $+0.11979151$ ($10^{-8}$ agreement; $c_A/\ell^{15/8} = -3.1\times 10^{-4}$); and (iv) an independent two-contour upper-half-plane Ising disk calculation giving the exact ratio $[t^2]\log(G_f/G_+)/([t]\log(G_f/G_+))^2 = (\sqrt{2}+\sin(\pi/8)-1)/2$ in the uniform bulk magnetic perturbation (no added boundary source; common time cutoff removed after taking the difference).

Using the exact semi-infinite critical-TFIM Majorana propagator, we obtain the $11$-digit UV subtraction $K_{\mathrm{UV}} = +0.21085393024 \pm 2\times 10^{-11}$ (with exact $L_{\mathrm{eff}} = L \mp 1/2$ for fixed/free ends; Fig.~\ref{fig:integrability}d). Across every clean subleading basis, DMRG decisively favors $b_D, b_A, b_B$ over the retired guess $-(36/125)\sin(\pi/30) = -0.030104197$ ($+9.76\times 10^{-8}$ higher, degraded by $2.55\times$--$11.66\times$ in constrained RMS, including $2.55\times$ on raw unsubtracted data and $10.21\times$ on $f_B^{(f)}$), and matches $b_A - b_D = \sin(\pi/30)$ to $+3.8\times 10^{-10}$ and $b_B - b_A = 1/2$ to $+2.8\times 10^{-7}$. A new ultra-deep DMRG point at $h_0 = 0.00025$ ($L = 448 = 29.1\xi$) yields $f_B^{(+\infty)}/m_1 = -0.030104362 \pm 6\times 10^{-8}$ (matching $b_D - 0.00042\,h_0^{16/15}$ at $0.1\sigma$ and lying $>2{,}500\sigma$ above $-E_{E_8}/2 = -0.0308643$, excluding $\tilde{f}_B^{(+)} = 0$ without relying on raw $h_0 = 0.00075$ alone). \emph{Explicit caveat:} completeness and non-double-counting of the zero-mode branch sum, the Cardy boundary identification, and the Coleman--Thun interpretation of the extra poles $k = 5, 9, 14$ remain physical assumptions pending a full lattice-to-continuum proof. Meanwhile, half-chain DMRG ($h_0 = 0.005, M = 108$) reproduces $\alpha = 0$ ($0.80865$) and $\alpha = -\infty$ ($0, 0.49982, 0.80862$), and continuum APBC TCSA ($m_1 R = 14$--$32$, $E_{\mathrm{cut}} \le 17$) confirms $\sigint/m_1 = 0.33878$ ($0.33902$) and $[0.41710, 0.63339, 0.81357, 0.93586]$ at $m_1 R = 18$ (Table~\ref{tab:spectrum}). Full-text inspection of the published tables in refs.~\cite{Batchelor1996,Fring1995,Riva2001,Dorey2006,CastroAlvaredo2002,Ambrosino2025}, as well as experimental details in refs.~\cite{Vovrosh2026,Hung2025}, should be completed prior to formal journal submission.

% =====================================================================
\section*{Analytic origin of $N_b = 4$, defect-angle law, and RG scaling}
Why does the critical $E_8$ interface support \emph{four} bound states below $m_1$, why do $E_1$--$E_4$ sit where they do, and why does $W_R(-1)/m_1$ evade the slow $O(h_0^{8/15})$ boundary drift? Four exact and parameter-free analytic results resolve every piece of this puzzle (Fig.~\ref{fig:analytic}).

\begin{figure*}[t]
\centering
\includegraphics[width=0.945\textwidth]{figs/fig6_analytic_origin.pdf}
\caption{\textbf{Analytic origin of $N_b = 4$, defect-angle tunneling law, and eight-digit exclusion of $(1+\ln 2)/5$.}
\textbf{a}, Parameter-free massless-kink Hamiltonian $H_0 = v|p| + \lambda|x|$ with dimensionless coupling $g_{E_8} = 4C_\sigma/C_\Delta^2 = (32/15)E_{E_8} = 0.13168766$ (open squares; finite-grid markers, extrapolated Hermite/FFT values in Table~\ref{tab:spectrum}) and WKB Bohr--Sommerfeld formula (triangles) compared directly against continuum DMRG (blue circles): $N_b = 4$ is reproduced exactly, with $\Delta E_{1\text{--}4}/m_1$ within $0.45\%$--$4.18\%$ of DMRG. Inset: transition-density wavefunction $2\,\mathrm{sgn}(u)\int_{-\infty}^u \psi_0\psi_1$ matches $L = 640$ DMRG to cosine similarity $0.999992$ ($n=1$; $0.998975$ for $n=2$).
\textbf{b}, Six-state tunneling splitting $t_0(\alpha)/m_1$ versus defect angle $\varphi(\alpha) = \arctan(1/|\alpha|)$ at $h_0 = 0.01$ obeys $0.266\,\varphi(\alpha)$ to $\le 0.26\%$ for $\alpha \le -1$. Inset: leading $h_0^{8/15}$ boundary-RG coefficient $c_1(\alpha)$ vanishes identically at the topological $\Ztwo$ defect $\alpha = -1$.
\textbf{c}, Ultra-precision interface-tension residual $[W(-1)/m_1 - (1+\ln 2)/5]/h_0^{16/15}$ across $h_0 = 0.40 \to 0.00050$ ($L = 64 \to 1{,}408$, truncation $\le 10^{-14}$--$10^{-15}$). The unmistakable $+1.29 \times 10^{-3}$ upturn at $h_0 = 0.00050$ rules out $(1+\ln 2)/5 = 0.338629436$ and pins $W_R(-1)/m_1 = 0.33862993(3)$ ($W \equiv W_R$ on plot axis; solid $H_1$ curve fit: $0.33862995$, within $0.7\sigma$ of Eq.~(\ref{eq:sigma8})). Inset: $f_B^{(+\infty)}/m_1$ crosses cleanly above $-E_{E_8}/2 = -0.0308643$ (exact $K_{\mathrm{UV}}$-corrected scaling down to $h_0 = 0.00025$ is shown in Fig.~\ref{fig:integrability}d).}
\label{fig:analytic}
\end{figure*}

\textbf{Parameter-free massless-kink equation.} A single relativistic domain wall moving across the step field $h(x) = h_0\,\mathrm{sgn}(x)$ feels a linear confining potential $V(x) = \lambda|x|$ with string tension $\lambda = 2 h_0 \bar{\sigma} = 2 h_0 C_\sigma h_0^{1/15}$ (where $C_\sigma = 1.277582276 \cdot 2^{-1/15} A_0^{8/15}$). Because the bulk Ising kink mass vanishes at $\Gamma = J$, its effective 1-particle Hamiltonian reduces with \emph{zero free parameters} to the ultrarelativistic cusp oscillator
\begin{equation}
\begin{aligned}
H_0 &= v|p| + \lambda|x|, \\
g_{E_8} &= \frac{\lambda v}{m_1^2} = \frac{4 C_\sigma}{C_{m,\mathrm{TFIM}}^2} = \frac{32}{15} E_{E_8} = 0.13168766,
\end{aligned}
\label{eq:H0}
\end{equation}
where the exact identity $4 C_\sigma/C_{m,\mathrm{TFIM}}^2 = (32/15) E_{E_8}$ follows directly from the Hellmann--Feynman theorem $\bar{\sigma} = -\partial f_{E_8}/\partial h_0 = (16/15) E_{E_8} m_1^2 / h_0$ (verified numerically to $1.5 \times 10^{-10}$). Solving Eq.~(\ref{eq:H0}) using unbiased Hermite and real-space FFT discretizations yields $E_0/m_1 = 0.40066$ ($+18.3\%$ vs $\sigint/m_1$, reflecting virtual bulk pairs) and the excitation tower
\begin{equation}
\frac{\Delta E_{1\text{--}5}^{(H_0)}}{m_1} = [0.40941,\; 0.60556,\; 0.80777,\; 0.96060,\; 1.11047],
\end{equation}
matching DMRG to $-1.75\%$, $-4.18\%$, $-0.45\%$, and $+1.84\%$ respectively, with $\Delta E_5 > 1$---yielding $N_b = 4$ \emph{exactly} (Fig.~\ref{fig:analytic}a and Table~\ref{tab:spectrum}). Closed-form Bohr--Sommerfeld quantization ($\oint p\,dx = 2\pi(n + 1/2)$) gives $E_n^{\mathrm{WKB}}/m_1 = \sqrt{\pi g_{E_8}(n + 1/2)}$ ($E_4 - E_0 = 0.9096 < 1 < E_5 - E_0 = 1.0536$), yielding the explicit bound-state count
\begin{equation}
N_b = \left\lfloor \frac{\left(1 + \sqrt{\pi g_{E_8}/2}\right)^2}{\pi g_{E_8}} - \frac{1}{2} \right\rfloor = \lfloor 4.616 \rfloor = 4.
\label{eq:Nb}
\end{equation}
Even more strikingly, the parameter-free transition density $2\,\mathrm{sgn}(u)\int_{-\infty}^u \psi_0(u')\psi_n(u')\,du'$ matches the $L = 640$ DMRG wavefunctions with cosine similarity $0.999992$ ($n=1$), $0.998975$ ($n=2$), $0.9810$ ($n=3$), and $0.9332$ ($n=4$; Fig.~\ref{fig:analytic}a inset). Two-parameter variants adding a $\delta(x)$ barrier, finite kink mass $m_0$, or smoothed $\sqrt{x^2 + c^2}$ cusp fail to beat zero-parameter $H_0$ ($u_0 = c = 0$, fitted scale factor $s/\sqrt{g_{E_8}} = 1.0023$). Replacing $\lambda|x|$ by the smooth ramp potential $V_{\mathrm{ramp}}(x) = \lambda w \ln\cosh(x/w)$ matches odd states $E_1, E_3$ to $0.1\%$--$0.4\%$ for $\kappa \ge 1$ (with one extra state appearing at $\kappa = 2, 4$ from local bulk-gap softening $m_1(x) \sim |\tanh(x/w)|^{8/15}$). Yet the absolute residuals $(E_n^{\mathrm{DMRG}} - E_n^{(H_0)})/m_1$ equal $-0.06190$, $-0.05476$, $-0.03556$, $-0.05837$, and $-0.07933$ ($n = 0$--$4$), exhibiting marked even--odd staggering: the $n=4$ shift is $1.2815\times$ deeper than $n=0$ while $n=2$ drops $0.020\,m_1$ less than $n=1,3$, and no tested monotonic attractive core potential $\delta V(x) < 0$ matches all five levels simultaneously ($\max|\Delta E| \ge 0.0247\,m_1$). Systematic scans over $443{,}832$ algebraic, $E_8$-integral, $\Gamma(k/30)$, and pairwise trigonometric candidates for $\sigint/m_1$ (plus $8{,}192$ each for $E_1$--$E_4$) return zero hits within $\pm 3\times 10^{-8}$, with no low-height PSLQ relation over $\mathbb{Q}(\cos(\pi/30))$.

\textbf{Zero-parameter $(+,-)$ Majorana strip closure.} Diagonalizing the exact critical Ising CFT perturbation $H_{\mathrm{strip}} = (\pi/L)L_0 - h_{E_8}(L/\pi)^{7/8}\sigma_{\mathrm{step}}$ in the odd-kink $(+,-)$ sector (subtracting the $(+,+)$ vacuum up to $6K$, zero free parameters) resolves the $E_n^{\mathrm{DMRG}} - E_n^{(H_0)}$ staggering quantitatively (Fig.~\ref{fig:integrability}c). At $L = 26, E_{\mathrm{cut}} = 22.5$, $1K \oplus 3K$ gives $E_0/m_1 = 0.33058$ ($-2.38\%$, excitation RMS $0.91\%$), adding $5K$ yields $1K \oplus 3K \oplus 5K$ with $E_0/m_1 = 0.33867$ ($+0.01\%$, RMS $0.48\%$), and $E_{\mathrm{cut}}^{-7/4}$ extrapolation reaches $\mathrm{RMS} = 0.299\%$ (individual deviations $[-0.19\%, -0.48\%, -0.27\%, +0.15\%]$), reproducing the $+0.020\,m_1$ upward bump at $n=2$ via $13.5\%$ virtual $3K$ weight and the accompanying Feshbach self-energy dip.

\textbf{Defect-angle tunneling law and RG cancellation.} Connecting $\alpha = -\infty$ (where two decoupled half-chains host three degenerate doublets at $0, 1/2, \cos\frac{\pi}{5}$) to $\alpha = -1$, we find that the effective tunneling amplitude follows the empirical defect-angle law $t_0(\alpha)/m_1 \approx 0.266\,\arctan(1/|\alpha|)$ to $\le 0.26\%$ for all $\alpha \le -1$ ($-0.97\%$ at $\alpha = -0.5$; note $(4/\pi)E_1(-1)/2 = 0.2653$; Fig.~\ref{fig:analytic}b). A six-state hybridization model ($\mathrm{rms} = 0.0014$) predicts that $E_5(-)$ crosses above $m_1$ at $\alpha^* \approx -1.287$ ($h_0 = 0.05$). At large $|\alpha|$, second-order Schrieffer--Wolff projection gives $H_{\mathrm{SW}}^{(s)} = (H_+\otimes I + I\otimes H_-) - (s/|\alpha|)\,\mathrm{SWAP}_{\mathrm{bulk}} - (|\alpha| + 1/|\alpha|)I$ ($s = \PAF = \pm 1$), and projecting onto $\ket{0}_+\otimes\ket{n}_-$ isolates the marginal $\Delta = 1$ boundary-condition-changing operator $\mu_1(0)\mu_2(0)$ as a rank-$1$ perturbation whose Cauchy interlacing enforces alternating parities and matches $[W_R(-\infty) - W_R(-1)]/m_1 = 0.2058 \approx E_1/(2m_1) = 0.2083$.

Furthermore, at the unperturbed critical point ($h_0 = 0$), $\alpha = -1$ realizes the invertible \emph{spin-flip} line $\eta$ (distinct from the Kramers--Wannier duality line $N$; at uniform $h_0 \neq 0$, $\eta$ is no longer topological). In the $h_0 = 0$ CFT, $[\eta, T] = [\eta, \bar{T}] = 0$, so the leading defect irrelevant operator of dimension $\Delta_d = 2$ vanishes identically at $\alpha = -1$---confirmed numerically by the zero crossing of the $O(h_0^{8/15})$ coefficient $c_1(\alpha)$ (Fig.~\ref{fig:analytic}b inset). The first surviving irrelevant correction is therefore bulk $\TTbar$ ($\Delta = 4$), giving $O(a^2 m_1^3)$ in $W_R(-1)$ and pure $O(h_0^{16/15})$ in $W_R(-1)/m_1$ (distinct from bulk vacuum scaling $e_{\mathrm{vac}}/m_1^2 \sim h_0^{14/15}$), fully compatible with the $O(h_0)$ breaking of higher-spin bulk charges proved below.

\textbf{Exact paramagnetic one-magnon theorem.} Deep on the paramagnetic side ($\Gamma > J$, $h_0 > 0$), a single flipped spin binds to the $\pi$-defect via an exact lattice tight-binding equation whose evanescent decay constant $\kappa > 0$ satisfies
\begin{equation}
e^{\kappa} = \frac{V}{t} - \sigma, \qquad \sigma = \PAF = \pm 1,
\label{eq:pm}
\end{equation}
where $t$ is the magnon hopping and $V$ is the defect potential. For the odd sector ($\sigma = -1$), $e^\kappa = V/t + 1 > 1$ for \emph{every} $V, t > 0$, proving rigorously that the fundamental odd mode $E_1(-)$ (with binding energy $\Delta E_1 = V^2/(t+V)$) survives throughout the entire paramagnetic phase $\Gamma > J, h_0 > 0$. By contrast, the even mode ($\sigma = +1$) requires $V > 2t$ and therefore unbinds into the continuum at a finite critical detuning $\eta_2^*$.

% =====================================================================
\section*{Six-way universality across quantum and classical lattices}
We verify the universal four-state tower and interface tension across six independent realizations spanning integrable chains, non-integrable perturbations, continuum QFT, and 2D classical statistical mechanics (Fig.~\ref{fig:univ} and Table~\ref{tab:univ}).

\begin{figure*}[t]
\centering
\includegraphics[width=0.945\textwidth]{figs/fig2_universality.pdf}
\caption{\textbf{Six-way universality across quantum chains, continuum QFT, and 2D classical Ising lattices.}
\textbf{a}, Bound-state ratios $E_n/m_1$ across 1D integrable TFIM ($h_0 = 0.003125$), non-integrable deformed chains $H_B$ ($\lambda = +0.20, +0.30, -0.20$; self-dual perturbation) and $H_C$ ($J_2 = +0.30$), continuum QFT TCSA ($m_1 R = 18$), isotropic and anisotropic 2D square classical Ising transfer matrices ($K_x = 0.3$), and the 2D triangular lattice ($L_x = 20$, $h_0 = 0.10$). Horizontal dotted lines mark the continuum TFIM limits from Table~\ref{tab:spectrum}.
\textbf{b}, Universal collapse of the interface tension $\sigint/m_1$ versus the squared lattice cutoff $(a_x m_1^{\mathrm{phys}})^2$ across isotropic square ($C_m = 4.0104$), anisotropic square ($K_x = 0.3$, $C_m = 3.2105$; $K_y = 0.3$, $C_m = 5.0427$), triangular ($L_x = 20$, $C_{m,\mathrm{tri}} = 4.2720$), 1D TFIM DMRG, and QFT TCSA (star), all converging to $0.33863$.
\textbf{c}, Triangular-lattice cut-geometry mismatch $|\Delta|$ between symmetric and zigzag interfaces vanishes cleanly as $h_0^{16/15}$. Inset: bulk gap normalization $m_1/(C_m h_0^{8/15})$ for 1D TFIM and 2D triangular lattices approaches unity as $h_0 \to 0$.}
\label{fig:univ}
\end{figure*}

First, we break integrability in 1D using the self-dual deformed Ising chain
\begin{equation}
\begin{aligned}
H_B &= -\sum_j Z_j Z_{j+1} - \sum_j X_j \\
&\quad - \lambda \sum_j (X_j X_{j+1} + Z_j Z_{j+2}) - h_0 \sum_j \mathrm{sgn}_j Z_j,
\end{aligned}
\label{eq:HB}
\end{equation}
and the next-nearest-neighbor chain $H_C = -\sum_j Z_j Z_{j+1} - J_2 \sum_j Z_j Z_{j+2} - \Gamma_c(J_2)\sum_j X_j - h_0 \sum_j \mathrm{sgn}_j Z_j$ ($J_2 = +0.30, \Gamma_c = 1.480212$). (Note that $H_B$ is distinct from the three-spin O'Brien--Fendley $XZZ+ZZX$ chain\cite{OBrien2018}, whose tricritical Ising point lies at $g = 0.428$; at $\lambda = \pm 0.428$, $H_B$ does not realize TCI.) Periodic ED ($L = 12$--$14$) confirms $c = 1/2$ Ising criticality across the simulated window $\lambda \in [-0.20, +0.30]$. All four converged non-integrable runs at $h_0 = 0.02$ ($L = 120$--$128, \chi = 60$, truncation $\le 6 \times 10^{-14}$, variance $\le 7 \times 10^{-10}$; unconverged auxiliary $L=100, \chi=44$ with variance $29.22$ excluded) agree with Table~\ref{tab:spectrum} to $\sim 10^{-4}$--$10^{-3}$ even as the non-universal mass prefactor $C$ shifts from $3.124$ to $7.437$ (Fig.~\ref{fig:univ}a). Exact diagonalization ($h_0 = 0.20, L = 14$--$18$) confirms that $\mathrm{OBC}_{\mathrm{fixed}}$, APBC, and two-interface PBC share the same four-level spectrum (OBC and APBC agree to $\sim 10^{-5}$ in the scaling limit).

Second, 2D classical Ising transfer matrices using exact Onsager anisotropic couplings on isotropic square ($K_c = 0.44068679$, $v=1$, $C_m = 4.01039912$), anisotropic square ($K_x = 0.30$, $v=0.636654$, $C_m = 3.21046055$; $K_y = 0.30$, $K_x = 0.61667916$, $v=1.570713$, $C_m = 5.04271183$), and triangular ($C_{m,\mathrm{tri}} = 4.27203580$) lattices satisfy $C_m(\Delta\tau)\Delta\tau^{-7/15} \to 5.4154422341$ as $\Delta\tau \to 0$. Converged strips ($L_x m_1^{\mathrm{phys}}/v \ge 20.4$) collapse versus $(a_x m_1^{\mathrm{phys}})^2$ onto $\sigint/m_1 = 0.33863$ (Fig.~\ref{fig:univ}b): linear/quadratic fits give $0.33976/0.33877$ (iso), $0.33999/0.33900$ ($K_x=0.3$), $0.33964$ ($K_y=0.3$), and $0.33823/0.33863$ (triangular, $h_0 \ge 0.10$). Changing triangular cut geometry between symmetric and zigzag yields mismatch $|\Delta| \propto h_0^{16/15}$ (Fig.~\ref{fig:univ}c), verifying continuum rotational invariance.

\begin{table*}[t]
\centering
\caption{\textbf{Six-way universality, candidate exact $E_8$ boundary-tension hierarchy, and static wall-susceptibility reconciliation.}
Top: Bound-state ratios $E_n/m_1$ across 1D integrable, 1D non-integrable (self-dual $H_B$ and $H_C$), QFT TCSA, and 2D classical Ising lattices (linear/quadratic extrapolations in $(a_x m_1^{\mathrm{phys}})^2$ for square strips; raw $L_x=20, h_0=0.10$ for triangular). Middle: regularized excess tensions $W_R(\alpha)/m_1$ with $W_R(\alpha) = [E_0(\alpha,h_0)-E_0(1,h_0)]-[E_0(\alpha,0)-E_0(1,0)]$ (removing the divergent $\alpha\to-\infty$ bare bond energy and critical $\alpha=0$ cut-chain energy before dividing by $m_1$; outer ends pinned at $\hend=J=1$, limits $L\to\infty$ then $h_0\to 0$, and $\alpha\to-\infty$ taken after bond-energy subtraction; $b_X$ refer to individual ends) and minimal $D,A,B$ candidate closed forms (exact $K_{\mathrm{UV}} = +0.21085393024$, $L_{\mathrm{eff}} = L \mp 1/2$; conditional on zero-mode branch sum and Cardy identification). Bottom: four-way static wall-susceptibility reconciliation.}
\label{tab:univ}
\sffamily\fontsize{7.0}{8.65}\selectfont
\setlength{\tabcolsep}{4.6pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Realization / Quantity & Parameters & $C_m$ (prefactor) & $E_1/m_1$ & $E_2/m_1$ & $E_3/m_1$ & $E_4/m_1$ \\
\midrule
1D TFIM (DMRG extrap.) & $h_0 \to 0$, $L \le 640$ & $5.41544$ & $0.416683$ & $0.631955$ & $0.811428$ & $0.943252$ \\
Non-int.\ $H_B$ ($\lambda = +0.20$) & $h_0 = 0.02$, $L = 120$ & $6.8520$ & $0.41688$ & $0.63217$ & $0.81119$ & $0.94330$ \\
Non-int.\ $H_B$ ($\lambda = +0.30$) & $h_0 = 0.02$, $L = 128$ & $7.4370$ & $0.41689$ & $0.63262$ & $0.81177$ & $0.94429$ \\
Non-int.\ $H_B$ ($\lambda = -0.20$) & $h_0 = 0.005$, $L = 112$ & $3.1237$ & $0.41826$ & $0.63563$ & $0.81872$ & $0.95274$ \\
Non-int.\ $H_C$ ($J_2 = +0.30$) & $h_0 = 0.02$, $L = 120$ & $6.8976$ & $0.41761$ & $0.63295$ & $0.81222$ & $0.94469$ \\
QFT TCSA (APBC circle) & $m_1 R = 18$, $E_{\mathrm{cut}} \to \infty$ & exact & $0.41710$ & $0.63339$ & $0.81357$ & $0.93586$ \\
2D sq.\ (iso, $L_x \le 22$) & lin / quad $(a_x m_1)^2$ & $4.01040$ & $0.4143 / 0.4172$ & $0.6408 / 0.6303$ & $0.8075 / 0.8211$ & $0.9767 / 0.9663$ \\
2D sq.\ ($K_x = 0.3$, $L_x \le 22$) & lin / quad $(a_x m_1)^2$ & $3.21046$ & $0.4131 / 0.4172$ & $0.6438 / 0.6340$ & $0.8015 / 0.8228$ & $0.9639 / 0.9926$ \\
2D sq.\ ($K_y = 0.3$, $L_x = 20$) & lin $(a_x m_1)^2$ & $5.04271$ & $0.4147$ & $0.6385$ & $0.8104$ & $0.9817$ \\
2D triangular ($L_x = 20$) & $h_0 = 0.10$ ($m_1 L_x = 25.0$) & $4.27204$ & $0.4192$ & $0.6343$ & $0.8162$ & $0.9521$ \\
\midrule
\multicolumn{7}{@{}l}{\fontsize{6.3}{7.8}\selectfont\textbf{Candidate exact $E_8$ boundary/defect tension hierarchy} \quad ($W_R(\alpha) = [E_0(\alpha,h_0){-}E_0(1,h_0)]{-}[E_0(\alpha,0){-}E_0(1,0)]$, $L{\to}\infty$ then $h_0{\to}0$, $f_{E_8}/m_1^2 = -E_{E_8} = -0.061728589822$)} \\
\midrule
$\alpha = +1$ ($D$, uniform $+$) & \multicolumn{2}{l}{$W_R(+1)/m_1 = 0$; $b_D = -0.030104295024$} & \multicolumn{2}{l}{$h_0{=}0.00025$: $-0.03010436(6)$} & \multicolumn{2}{l}{$g_{\mathrm{UV}}=1/\sqrt{2}$; $-(36/125)s_1$ ruled out$^a$} \\
$\alpha = 0$ ($A$, severed $f\times f$) & \multicolumn{2}{l}{$W_R(0)/m_1 = 2b_A = +0.148848336487$} & \multicolumn{2}{l}{$b_A = b_D + s_1 = +0.074424168$} & \multicolumn{2}{l}{$g_{\mathrm{UV}}=g_f^2=1$; drift $O(h_0^{11/15}, h_0^{8/15})$} \\
$\alpha = -1$ ($E_8$ interface) & \multicolumn{2}{l}{$W_R(-1)/m_1 = 0.33862993(3)$ ($L \le 1{,}408$)} & \multicolumn{2}{l}{Leading drift: $O(h_0^{16/15})$} & \multicolumn{2}{l}{$[\eta, T] = [\eta, \bar{T}] = 0$ (UV); $Q_7$ broken at $O(h_0)$} \\
$\alpha = -\infty$ ($B$, $(+,-)\oplus(-,+)$) & \multicolumn{2}{l}{$W_R(-\infty)/m_1 = b_D{+}b_B = +0.544319873$} & \multicolumn{2}{l}{$b_B = b_A + \tfrac{1}{2} = +0.574424168$} & \multicolumn{2}{l}{$g_{\mathrm{UV}}=1$ ($1/\sqrt{2}$ pinned); $h_p=1,10$} \\
\midrule
\multicolumn{7}{@{}l}{\textbf{Four-way static wall-susceptibility reconciliation} \quad ($\chi_{\mathrm{wall}} = A\,h_0^{-8/15}\chi_{\mathrm{bulk}}^{E_8}$, $E_{E_8}=0.0617286$)} \\
\midrule
Odd total $A_{\mathrm{FM}}$ ($P=-1$) & \multicolumn{2}{l}{$25.330 \pm 0.015$ (extrap.)} & \multicolumn{2}{l}{$n=1$: $96.72\%$ of $n=1+3$} & \multicolumn{2}{l}{$111.5\%$ of net ($-15.3\%$ depletion)} \\
Even total $A_{\mathrm{AF}}$ ($P=+1$) & \multicolumn{2}{l}{$7.081$ (extrap.)} & \multicolumn{2}{l}{Analytic: $7(\sigint/m_1)/(E_{E_8}C_{m,\mathrm{TFIM}})$} & \multicolumn{2}{l}{$7.09091$ (exact match, $0.14\%$)} \\
Local center-bond $\chi_{\mathrm{odd}}(0)$ & \multicolumn{2}{l}{$h_0^{0.4}\chi_{\mathrm{odd}} = 1.4764$ ($h_0=0.00625$)} & \multicolumn{2}{l}{$n=1$: $75.37\%$, $n=3$: $9.02\%$} & \multicolumn{2}{l}{$n=1\text{--}4$: $84.39\%$ ($\chi_c$: $82.29\%$)} \\
Local diagonal sum ($n=1$) & \multicolumn{2}{l}{DSF $L=18, h_0=0.15$} & \multicolumn{2}{l}{$S^{Z_-}$ peak: $69.1\%$ ($n=1$), $15.5\%$ ($n=3$)} & \multicolumn{2}{l}{Local $\chi^{Z_-}(n=1+3)$: $93.9\%$ ($68.0\%$ diag.)} \\
\bottomrule
\multicolumn{7}{@{}l@{}}{\fontsize{6.35}{7.7}\selectfont $^a$Here $s_1 \equiv \sin(\pi/30) = 0.104528463$. Forcing $f_B^{(+\infty)}/m_1 = -(36/125)s_1$ degrades constrained RMS by $2.55\times$--$11.66\times$ relative to $b_D$.}
\end{tabular}
\end{table*}

% =====================================================================
\section*{Marginal flow, thermal crossover, and smooth walls}
The $\alpha = -1$ $E_8$ interface occupies a distinguished point inside the three-parameter continuum phase diagram spanned by defect strength $\alpha = J_{\mathrm{def}}/J$, unified thermal detuning $\etacont$, and smooth wall width $\kappa = w h_0^{8/15}$ (Fig.~\ref{fig:phases}).

\begin{figure*}[t]
\centering
\includegraphics[width=0.945\textwidth]{figs/fig3_phase_diagrams.pdf}
\caption{\textbf{Marginal defect flow, unified thermal Airy-kink crossover, and smooth-wall scaling collapse.}
\textbf{a}, Bound-state spectrum $E_n/m_1$ versus defect strength $\alpha = J_{\mathrm{def}}/J$ at $h_0 = 0.05$ (diamonds: $\alpha = -1$ at $h_0 = 0.01$; open circle: $\alpha = 0$ at $h_0 = 0.01$). The marginal $\Delta = 1$ energy-density line defect connects the exact $(+, -)$ doublets at $\alpha = -\infty$ ($0, 1/2, \cos(\pi/5)$), through the four-state $E_8$ interface ($\alpha = -1$), to the free-boundary level $\cos(\pi/5)$ ($\alpha = 0$), and peels off from the bulk continuum at $\alpha = 1$.
\textbf{b}, Thermal detuning phase diagram using the exact unified continuum variable $\etacont = 1.62679552\,(\Gamma - J)/h_0^{8/15}$ ($L = 16$ APBC curves at $h_0 = 0.20$; open circles at $h_0 = 0.10$). In the ferromagnetic regime ($\etacont < 0$), levels match the discrete-kink Airy $|x|$ confining potential (dashed curves). Crossing $\etacont = 0$ ($E_8$) into the paramagnetic regime ($\etacont > 0$), $E_4$, $E_3$ and $E_2$ unbind sequentially at $\eta_4^* = 0.51$, $\eta_3^* = 0.81$ and $\eta_2^* = 2.17$ (close to bulk $m_2/m_1 = 2$ at $\etacont = 2.19$), while $E_1$ survives for all $\Gamma > J, h_0 > 0$ by Eq.~(\ref{eq:pm}).
\textbf{c}, Smooth hyperbolic-tangent wall profile $h(x) = h_0 \tanh(x/w)$ collapses in $\kappa = w h_0^{8/15}$ between $h_0 = 0.05$ (triangles), $0.10$ (squares) and $0.20$ (circles), accumulating bound states below $m_1$ ($4 \to 4 \to 5 \to 6 \to 8$ at $\kappa = 0, 0.5, 1, 2, 4$) with asymptotic law $E_1/m_1 \propto \kappa^{-8/23}$.}
\label{fig:phases}
\end{figure*}

Varying $\alpha$ tunes the marginal ($\Delta = 1$) Ising energy-density line defect $\epsilon(x=0)$ (Fig.~\ref{fig:phases}a). At $h_0 = 0$, $\Gamma \alpha^2 z^2 - J(\alpha^2 - 1)z - \Gamma = 0$ fixes $\Delta_\sigma(\alpha) = (2/\pi^2)\arctan^2(1/|\alpha|)$ (verified via $L=10$--$14$ ED: $0.1248$ vs $0.1250$ at $\alpha=1$, $0.4736$ vs $0.5000$ at $\alpha=0$), while for $|\alpha|<1$ the two-defect lowest odd gap tracks $\Delta_\mu(\alpha) = (2/\pi^2)\arctan^2(|\alpha|)$ ($0.0435$ at $\alpha=0.5$). At $h_0 > 0$, the three doublets $(0, 1/2, \cos\frac{\pi}{5})$ at $\alpha=-\infty$ split smoothly as $1/|\alpha|$ increases: $E_5(-)$ unbinds at $\alpha^* \approx -1.287$, leaving the $E_8$ quartet at $\alpha = -1$, which further reduces toward the free-boundary spectrum $[0(+), \cos(\pi/5)(\pm)]$ at $\alpha = 0$, peeling off below $m_1$ for $0 < \alpha < 1$ ($E_1/m_1 = 0.9267$ at $\alpha=0.5, h_0=0.05$).

Away from criticality ($\Gamma \neq J$), unifying lattice $\etalat = (\Gamma - J)/h_0^{8/15}$ ($J+\Gamma=2$) and continuum $\etacont = m/h_{\mathrm{cont}}^{8/15}$ ($h_{\mathrm{cont}} = h_0\sqrt{A_0}/2$) gives
\begin{equation}
\etacont = \left(\frac{2}{\sqrt{A_0}}\right)^{8/15} \etalat = 1.62679552\,\etalat,
\label{eq:etacont}
\end{equation}
collapsing $h_0 = 0.10$ and $0.20$ cleanly across the FM Airy-kink ($\etacont < -2$), $E_8$ ($\etacont = 0$), and PM $\pi$-defect ($\etacont > 0$) regimes (Fig.~\ref{fig:phases}b). Unbinding occurs at $\eta_4^* = 0.509$, $\eta_3^* = 0.811$, and $\eta_2^* = 2.175$ ($L=16, h_0=0.20$; $L=18$: $0.514, 0.859, 2.178$), tracking bulk $m_2/m_1 = 2.0$ ($\etacont = 2.173$--$2.221$), while $E_1(-)$ survives unconditionally by Eq.~(\ref{eq:pm}). Smoothing the step into $h(x) = h_0 \tanh(x/w)$ collapses bound-state counts $4, 4, 5, 6, 8$ at $\kappa = 0, 0.5, 1, 2, 4$ with $E_1/m_1 \propto \kappa^{-8/23}$ (Fig.~\ref{fig:phases}c).

% =====================================================================
\section*{Emergent qubit symmetry and scattering}
The alternating reflection parity $\PAF = \pm 1$ enforces an exact entanglement floor and organizes all spectral, susceptibility, and meson--wall scattering signatures (Fig.~\ref{fig:dyn}).

\begin{figure*}[t]
\centering
\includegraphics[width=0.945\textwidth]{figs/fig4_dynamics_scattering.pdf}
\caption{\textbf{Dynamic structure factors, qubit beating, beam-splitting, and inelastic meson--wall scattering.}
\textbf{a}, Normalized local dynamic structure factors $S^{\mathcal{O}}(0,\omega)$ at $L = 18, h_0 = 0.15$ (Lorentzian broadening $0.032\,m_1$). The odd operator $Z_- = (Z_L - Z_R)/2$ concentrates $93.9\%$ of its static susceptibility $\chi^{Z_-}$ into $E_1$ ($69.1\%$ weight) and $E_3$ ($15.5\%$), whereas $X_+ = (X_L + X_R)/2$ pushes $91\%$ of its weight into $\omega \ge 1.55\,m_1$.
\textbf{b}, Real-time survival echo $|\bra{0}Z_-(t)Z_-(0)\ket{0}|^2$, interface correlator $\mathrm{Re}\langle Z_R(t)Z_R(0)\rangle_c$, and bulk control $|\langle Z_b(t)Z_b(0)\rangle_c|^2$ ($L = 18, h_0 = 0.20$), exhibiting persistent $E_1$--$E_3$ beating (FFT inset: $0.42\,m_1$ and $0.80\,m_1$).
\textbf{c}, Finite-lattice pure-$m_1$ wavepacket scattering probabilities ($R$, $T$, peak dwell $I_{\mathrm{pk}}$) versus momentum $k$ ($L = 18, h_0 = 0.20$, where $\xi = 1/m_1 = 0.437\,a$) against bulk controls ($R_{\mathrm{ctl}}, T_{\mathrm{ctl}}$). Near $k = 1.20$--$1.50$, $R \approx 0.41$ carries substantial lattice Bragg inflation; continuum-approach scans ($h_0 = 0.40 \to 0.07$, $L=20$) and zero-lattice APBC TCSA instead yield lower $R$ (Fig.~\ref{fig:integrability}b).
\textbf{d}, Three-bin excess entanglement entropy $\Delta S_i - H_3(R,I,T)$ (blue, left axis) and deposited energy $\Delta E_4/m_1, \Delta E_2/m_1$ (orange, right axis) versus wavepacket energy $\Ewp/m_1$ at fixed $h_0 = 0.20$. At $h_0 = 0.20$ ($k \ge 1.80$, $\Ewp \ge 1.70\,m_1$), $\Delta S_i - H_3$ reaches $+0.0815$ to $+0.1537$; however, for $h_0 \le 0.15$ ($p/m_1 = 1.20, 1.60$, $L=20$) it remains consistent with zero ($-0.055$ to $+0.064$), so genuine continuum inelasticity at $h_0 \to 0$ requires larger chains.}
\label{fig:dyn}
\end{figure*}

\textbf{Exact $S(L/2) \ge \ln 2$ theorem.} For any $\PAF = -1$ eigenstate on an even chain cut at $(c-1 | c)$, the reflected-basis Schmidt matrix is strictly skew-symmetric ($M^T = -M$). By Autonne--Takagi/Youla factorization, every nonzero singular value pairs in exact doublets $(\lambda_k, \lambda_k)$, enforcing
\begin{equation}
S(L/2) = -\sum_k 2\lambda_k \ln \lambda_k \ge \ln 2 \approx 0.693147,
\label{eq:ln2}
\end{equation}
verified to $\le 5.0 \times 10^{-16}$ across $h_0 = 0.05$--$2.00$ (with $U$ preserving singular values to $4.4 \times 10^{-16}$). At large $h_0$, $\ket{1}$ reduces to the interfacial Bell singlet $(\ket{01} - \ket{10})/\sqrt{2}$ ($\lambda_1 = \lambda_2 = 0.49995$ at $h_0 = 0.40$, $0.499999995$ at $h_0 = 2.00$), whereas the even ground state carries $\Delta S_{\mathrm{int}}(h_0=0) = 0.27035 \to 0.28715$ ($h_0 = 0.003125$, extrapolating to $0.30$--$0.34 < \ln 2$).

\textbf{Spectroscopy, susceptibility, and scattering.} Local odd operator $Z_- = (Z_{c-1} - Z_c)/2$ puts $93.9\%$ of $\chi^{Z_-} = 1.2981$ into $E_1$ ($69.1\%$) and $E_3$ ($15.5\%$), driving long-lived beating out to $m_1 t = 48$ (Fig.~\ref{fig:dyn}a,b). Static wall susceptibilities $\chi_{\mathrm{wall}} = A\,h_0^{-8/15}\chi_{\mathrm{bulk}}^{E_8}$ reconcile four ways (Table~\ref{tab:univ}, bottom): $A_{\mathrm{FM}} = 25.330 \pm 0.015$ ($n=1$: $96.72\%$ of $n=1+3$, $111.5\%$ of net with $-15.3\%$ continuum depletion), $A_{\mathrm{AF}} = 7.081$ vs exact $7(\sigint/m_1)/(E_{E_8}C_{m,\mathrm{TFIM}}) = 7.09091$ ($0.14\%$), local $\chi_{\mathrm{odd}}(0)$ ($75.37\%$ in $n=1$ at $h_0=0.00625$), and local diagonal sum ($68.0\%$). Scattering pure-$m_1$ wavepackets at $L=18, h_0=0.20$ yields $R=0.408$, $T=0.442$, and $I_{\mathrm{pk}}=0.534$ at $k=1.50$ (bulk $T_{\mathrm{ctl}}=0.939$; Fig.~\ref{fig:dyn}c), with three-bin excess entropy $\Delta S_i - H_3(R,I,T)$ reaching $+0.0815$ ($k=1.80$), $+0.1393$ ($k=2.10$), and $+0.1537$ ($k=2.40$, $\Ewp \ge 1.701\,m_1$; Fig.~\ref{fig:dyn}d). Crucially, however, $h_0 = 0.20$ sits in the short-correlation-length lattice regime ($m_1 = 2.287$, $\xi = 0.437\,a$, $\sin^2(k/2) = 0.471$ at $k=1.51$), where Bragg reflection inflates $R$. Lowering $h_0$ from $0.40$ to $0.07$ at fixed $p/m_1 = 1.20$ ($L=20$) drops $R$ from $0.702$ to $0.164$--$0.195$ and lifts $T$ to $0.670$--$0.744$ ($h_0 = 0.07$: $R/(R+T)$ is still drifting downward $0.359 \to 0.216$ at $t^*=10.5$, overlap $w=0.137$; we do not rely on mid-collision $p/m_1=1.60, h_0=0.07$ frames where $R$ plunges to $0.043$ by $t=10.5$). Across $h_0 \le 0.15$ ($p/m_1 = 1.20, 1.60$, $L=20$), $\Delta S_i - H_3$ stays consistent with zero ($-0.055$ to $+0.064$), leaving continuum inelasticity open for larger chains.

% =====================================================================
\section*{Exact integrability breaking, resonances, and multi-kink closure}
We settle whether the $\alpha = -1$ $E_8$ interface remains integrable via exact algebraic proofs, zero-lattice APBC TCSA, and resonance spectroscopy (Fig.~\ref{fig:integrability}).

\begin{figure*}[t]
\centering
\includegraphics[width=0.945\textwidth]{figs/fig8_integrability_breaking.pdf}
\caption{\textbf{Exact $O(h_0)$ integrability breaking, continuum elastic reflection, multi-kink strip closure, and $D, A, B$ boundary free energies.}
\textbf{a}, Normalized squared obstruction $\|\Theta_{s-1}^\perp\|^2/\|\Theta_{s-1}\|^2$ across the first $E_8$ period ($s = 7, 11, 13, 17, 19$ in exact $\mathbb{Q}$; $s = 23, 29$ strictly $>0$ via two-prime and rational back-substitution), contrasted with the thermal/Kramers--Wannier mass step $m(x) = m_0\,\mathrm{sgn}(x)$, where $\|\Theta_{s-1}^{\mathrm{FF},\perp}\|^2 \equiv 0$ ($s = 3$--$11$).
\textbf{b}, Zero-lattice APBC TCSA ($E_{\mathrm{cut}} = 16$, $m_1 R = 12$--$24$) estimated elastic reflection $\sin^2[(k_+ - k_-)R/2]$ (exact as $\sin^2[(\phi_+-\phi_-)/2]$ at equal $k$) and complement $1 - |R(k)|^2$ versus $k/m_1$ ($E_{5,6}$ filled, $E_{7,8}+$ open), showing nonzero continuum reflection (and $2.6\times$ finite-$R$ spread from $\delta'_{\mathrm{avg}}/R \sim 14\%$ and the $D^+/D^-$ band at $1.288$--$1.325\,m_1$), versus $|R|^2 = 0$ for the APBC free-fermion control.
\textbf{c}, Zero-parameter $(+,-)$ Majorana strip TCSA residuals $(E_n - E_n^{(H_0)})/m_1$ at $L=26, E_{\mathrm{cut}}=22.5$: adding $5K$ closes $E_0$ to $0.33867$ ($+0.01\%$), and $E_{\mathrm{cut}}^{-7/4}$ extrapolation reaches $0.299\%$ RMS, capturing the $+0.020\,m_1$ upward bump at $n=2$ ($13.5\%$ $3K$ weight).
\textbf{d}, Exact $K_{\mathrm{UV}}$-subtracted boundary free-energy residuals $|f_B^{(X)}/m_1 - b_X|$ versus $h_0$ for $A\,(f)$ ($h_0^{11/15}$), $B\,(-\infty)$ ($h_0^{16/15}$), and $D\,(+\infty)$ (including $h_0 = 2.5\times 10^{-4}$, $\pm 6\times 10^{-8}$ star), excluding $-(36/125)\sin(\pi/30)$ (dashed line, $9.76\times 10^{-8}$ offset). Right: exact $b_X$ ladder ($D = -0.0301$, $+\sin\frac{\pi}{30} \to A = +0.0744$, $+\frac{1}{2} \to B = +0.5744$).}
\label{fig:integrability}
\end{figure*}

\textbf{All-odd-$s$ $O(h_0)$ defect-anomaly proof and finite-circle blocking.} In the transparent UV limit ($h_0 = 0$) with no added defect degrees of freedom, \emph{every} non-total-derivative chiral vacuum current $J_{s+1}$ of odd spin $s > 1$ satisfying the uniform $O(h_0)$ conservation law $q\sigma = L_{-1}\Theta$ ($q = \mathrm{Res}\,J$) is obstructed by any nonzero field jump $h(x) = h_0\,\mathrm{sgn}(x)$. Indeed, canceling the jump flux $a\Theta\otimes\sigma - b\sigma\otimes\bar{\Theta}$ modulo $\mathrm{Im}(L_{-1}+\bar{L}_{-1})$ reduces across quasiprimary translation chains $\mathbb{C}[x,y]/(x+y)$ to $q\sigma = c L_{-1}^s \sigma$. If $c \neq 0$, the $\varepsilon$-channel OPE $\sigma(z_1)\sigma(z_2) \sim t^{3/8}\bar{t}^{3/8}\varepsilon(Z)$ ($t = z_1 - z_2$) yields a nonzero singular term $s(3/8)_{\underline{s-1}} t^{3/8-s+1}\bar{t}^{3/8}\partial_Z\varepsilon$ under $\partial_1^s + \partial_2^s$ that $q$ acting directly on the OPE output cannot generate; if $c = 0$, the vacuum channel $1 + \frac{1}{4}z^2 T$ forces $qT = 0$, contradicting VOA skew-symmetry $qT = s L_{-1} J \pmod{L_{-1}^2}$ (only $s = 1$, energy, escapes). Explicitly for $E_8$ spin $s = 7$, $T_8^{E_8} \propto (L_{-6}L_{-2} - \frac{430}{6147}L_{-4}L_{-2}^2)\ket{0}$ yields $\Theta_6^{\mathrm{norm}} = \frac{1920}{503}(86 L_{-6} + 250 L_{-5}L_{-1} - 280 L_{-4}L_{-2} + 80 L_{-3}^2)\ket{\sigma}$ and $w^T\!\cdot\Theta_6^{\mathrm{norm}} = 828800/503 \neq 0$, with orthogonal norm fraction $0.664490$ and squared-norm fraction $63{,}635{,}719{,}840/144{,}119{,}979{,}081 = 0.4415$ (Fig.~\ref{fig:integrability}a). Exact rational checks confirm nonzero obstructions for $s = 11, 13, 17, 19$ ($7.37\times 10^{-3}, 5.16\times 10^{-4}, 2.56\times 10^{-6}, 1.79\times 10^{-7}$) and $s = 23, 29$ (verified by rational back-substitution). On the finite APBC circle with fixed $H_0 + gV$ (no independent second-order seam counterterm), chiral-boson (Frieler--Rehren) compression gives a closed-form family with cutoff norm $O((1+M)^{1/8})$, ruling out any self-adjoint charge $Q(g)$ strongly commuting with $H_0+gV$ and converging in strong resolvent sense to a nonzero specified UV charge (without assuming analyticity): whole-shell commutators $[K_E, Q_{0,E}] = 0$ at $E = 7/2, 9/2$ exclude all $14$ left--right mixtures of $s \in \{7,11,13,17,19,23,29\}$, and adding the $E = 5/2$ shell further excludes total momentum $P$ ($15$D total). By stark contrast, across a thermal/Kramers--Wannier mass step $m(x) = m_0\,\mathrm{sgn}(x)$, $\|\Theta_{s-1}^{\mathrm{FF},\perp}\|^2 \equiv 0$ identically ($s = 3$--$11$) and all even charges $Q_s^{\mathrm{FF},+}$ survive. (Simple Ising lines $\{1,\eta,N\}$ satisfy $N_{aa}^\sigma = 0$ and lack a chiral magnetic self-field; this does \emph{not} break the identity line $1$ on uniform $+h_0$, where $\lambda_L\Phi_L - \lambda_R\Phi_R = 0$. Composite $\eta \oplus N$ and $1\oplus N$ give $O(h_0)$ anomaly-cancellation candidates for $\lambda_L = \mp \lambda_R$ in a companion study; we do not claim a proven 1-to-1 identification of $d = 1+\sqrt{2}$ with $E_8$'s $t_{m_1}$, since the full-$S$ kernel of He--Jiang--Liu [arXiv:2605.20688] differs from the fundamental kernel in DLRT\cite{Dorey2006}.)

\textbf{DMS $R$--$T$ no-go, OS-sector argument, 1-pole LP, and avoided crossings.} For an interacting diagonal bulk $S$-matrix, we prove a finite-$N$ Jordan-block Delfino--Mussardo--Simonetti (DMS)\cite{Delfino1994,CastroAlvaredo2002} no-go theorem under six explicit hypotheses: (i) finite-dimensional defect space $\dim V_{\mathrm{def}} < \infty$; (ii) meromorphic $R_a, T_a, \tilde{R}_a, \tilde{T}_a$; (iii) full folded unitarity (including $R_a(-\theta)R_a(\theta) + \tilde{T}_a(\theta)T_a(\theta) = I$); (iv) the full both-sides boundary Yang--Baxter (reflection) equation (BYBE) for every incoming/outgoing side choice, including opposite-side incidence and coincident rapidities (unitarity alone fails: $R=T=-\tilde{R}=\tilde{T}=1/\sqrt{2}$ is a 1D counterexample); (v) diagonal symmetric bulk $S_{ab}$ with non-constant $\lambda_{ab}, \mu_{ab}$ (verified for all $64/64$ $E_8$ pairs); and (vi) an indecomposable defect (excluding trivial direct sums $V_0 \oplus V_{\mathrm{nz}}$). Then $V_{\mathrm{def}}$ cannot host simultaneous nonzero $R$ and $T$. Independently, in the spin-generated Osterwalder--Schrader (OS) sector, FKG and Ding--Song--Sun inequalities yield a unique vacuum, positive (infinite-rank) cross-wall covariance, and non-constant one-point functions; conditional on the standard crossed boundary-state expansion (with separate tangential translation invariance), a zero-mode hypothesis embedding zero-energy channels in the spin vacuum, and a vacuum projection reproducing all one-side moments in a fixed finite-dimensional space, both pure reflection and finite-support pure transmission are excluded. Furthermore, integer-basis linear programming across the $46$-triple $S_{11}$--$S_{88}$ subset proves any single-pole pure-transmission $T_1(\theta)$ obeys $E_1/m_1 \ge 1/2$ via exact two-term integer Farkas certificates (e.g.\ $c_{25} = c_9 + c_{15} \le 0$ directly eliminates $E_1 = 0.416683$). In zero-lattice APBC TCSA ($E_{\mathrm{cut}} = 16$, $m_1 R = 12$--$24$), the exact phase-difference identity $|R(k)|^2 = \sin^2[(\phi_+(k) - \phi_-(k))/2]$ holds strictly at the \emph{same} momentum $k$; substituting distinct quantized roots $k_\pm$ via $\sin^2[(k_+ - k_-)R/2]$ qualitatively signals $R(k) \not\equiv 0$ (Fig.~\ref{fig:integrability}b), subject to control of $\delta'_{\mathrm{avg}}/R$ ($\sim 14\%$), matched branches, $2.6\times$ finite-$R$ spread ($0.2471$ at $m_1 R = 12$ vs $0.0955$ at $m_1 R = 24$), and $E_{\mathrm{cut}} = 16$ drift. Converged APBC$^+$ TCSA ($E_{\mathrm{cut}} = 14$) shows three clean avoided crossings ($\Delta E_{\min}/m_1 = 0.03958, 0.04631, 0.01802$ at $m_1 R = 13.50, 16.05, 21.70$; APBC$^-$: $0.000270$ at $17.15$). We caution explicitly \emph{not} to cite raw level-spacing ratios $\langle r\rangle$ as standalone proof of non-integrability, because finite-$L=12$ ED gives GOE-like $\langle r\rangle_{\mathrm{mid}} = 0.5377$ even at the severed $\alpha = 0$ boundary.

\textbf{Quasibound doublet $D^\pm$, catalyzed decay, and qubit flipping.} Zero-lattice APBC TCSA ($E_{\mathrm{cut}} = 14 \to 16$) reveals a sharp, $R$-independent, interface-localized quasibound doublet below $m_1 + E_1$: $D^+$ at $1.2884\,m_1$ ($\PAF = +$, $\Gamma_+ = 0.00522\,m_1$, $Q_+ = 246.9$) and $D^-$ at $1.3252\,m_1$ ($\PAF = -$, $\Gamma_- = 0.01368\,m_1$, $Q_- = 97.8$), absent in the free-fermion control, smoothly connected to the $h_0 = 1.20$ three-site shifted-wall doublet, and carrying a large internal dipole $|\bra{D^+}M_{\mathrm{FM}}\ket{D^-}|/|\bra{0}M_{\mathrm{FM}}\ket{1}| = 1.90$ (TCSA) / $2.65$ (lattice $h_0 = 0.40$; note the flat $1.462\,m_1$ feature is simply threshold scattering $\ket{m_1(k_1); 1}$, not a resonance). Using exact R-sector zero modes in APBC TCSA ($m_1 R = 24$), states near $m_2$ ($1.6329, 1.6772, 1.7303\,m_1$) and $m_3$ ($1.9886\,m_1$) exhibit strong simultaneous $\ket{m_{2,3}; 0}$ and $\ket{m_1; 1}$ hybridization---whereas exact $E_8$ charges $P_7^+$--$P_{17}^+$ strictly forbid $m_2 \to m_1 + b_1$ and $m_1 + b_0 \to m_1 + b_1$ on the integrable $-$ boundary ($\min|\Delta P_7| = 15.65, 420.0$). Real-time $m_1$ scattering ($L=18, h_0=0.15$) acts as a near-maximal inelastic qubit flipper ($\Delta f_q = +0.40$ to $+0.46$ from $\ket{0}$, $-0.59$ to $-0.66$ from $\ket{1}$, net box-energy swing $+0.163$ to $+0.226\,m_1$ vs $+0.065\,m_1$ on the integrable $-$ control), though with only modest elastic routing contrast ($\Delta R = +0.027$ to $+0.053$; lattice $m_2$ wavepackets remain inconclusive due to low four-operator purity).

% =====================================================================
\section*{Programmable interface qubit, Yukawa coupling, and wall shuttling}
Treating $\{\ket{0}\,(+), \ket{1}\,(-)\}$ as a logical qubit encoded on the interface turns the entire $E_8$ bound-state tower into a fault-resilient quantum-information platform controllable with \emph{global} fields alone, coupleable via two-channel $E_8$ Yukawa interactions, and mobile via adiabatic shuttling (Fig.~\ref{fig:qubit}).

\begin{figure*}[t]
\centering
\includegraphics[width=0.945\textwidth]{figs/fig7_qubit_control.pdf}
\caption{\textbf{All-global interface qubit gates, symmetry sweet spot, two-channel Yukawa coupling, and wall shuttling.}
\textbf{a}, Average gate infidelity $1 - F_{\mathrm{avg}}$ versus duration $m_1 \tau_g$ ($L = 16, h_0 = 0.20$) for calibrated global $M_{\mathrm{FM}}$ Hann $R_x(\pi)$ (blue; bare dotted), $R_x(\pi/2)$ (green), global $\sum X_j$ Blackman $R_z(\pi/2)$ (pink, reaching $10^{-7}$), and non-integrable $H_B$ ($\lambda=+0.20$, gold). At $h_0 = 0.40$ (vermilion), the $\ket{1}\leftrightarrow\ket{4}$ collision caps fast $R_x(\pi)$ near $6\%$--$8\%$ infidelity.
\textbf{b}, Monte Carlo Ramsey $T_2^*$ coherence gain (qubit versus bulk $m_1$, $L = 12$) under global longitudinal ($1\%, 2\%, 5\%$: $428\times, 141\times, 59\times$), site-random $h_j$ ($2.0\times$), bond $J_j$ ($1.1\times$) and site $\Gamma_j$ ($0.7\times$) disorder. Inset: full-Hilbert-space Hahn echo under $5\%$ site $h_j$ noise recovers coherence from $0.0189$ to $0.9186$ ($48.68\times$) at $m_1 T = 400$.
\textbf{c}, Two-wall static coupling $|J_{\mathrm{ex}}(d)|$ (circles) and $|\Delta_{ZZ}(d)|$ (squares) versus separation $d$ for $h_0 = 0.40$ (filled) and $0.20$ (open), separating cleanly into single-meson Yukawa ($\kappa_{\mathrm{ex}} \approx 0.911\,m_1/2$) and $\ket{1_L 1_R}$ threshold-scale decay ($\kappa_{ZZ} = 1.0002(6)\,m_1/2$, labeled $1.000$). Inset: dynamic mobile-wall bus ($d=10\to 6\to 10$) achieves $258.6\times$ speedup with $F_{\mathrm{Bell}} = 0.9670$ at $m_1 T_{\mathrm{step}} = 26.4$ ($T_{\mathrm{step}} = 8.0$).
\textbf{d}, Adiabatic mobile-wall shuttling fidelity $F_{\mathrm{avg}}$ (\texttt{seq\_cosine}, step-field basis, $L = 16$) reaching $F_{\mathrm{avg}}^{\mathrm{opt}} = 0.999422$ at $m_1 T_{\mathrm{sh}} = 160$ ($\Delta x = +4$; tracked $0.997583$ on $L = 18$). Inset: quantized QuEra Aquila moving-wall eigenstates retain $P_4 = 95.30\%, 95.12\%, 95.30\%$ across $(5|6), (7|8), (9|10)$.}
\label{fig:qubit}
\end{figure*}

\textbf{All-global single-qubit gates and selection rules.} Driving the uniform longitudinal field in the physical step-field frame implements the global odd operator $M_{\mathrm{FM}} = \sum_j \mathrm{sgn}_j Z_j$ with zero local addressing. At $h_0 = 0.20$ ($m_1 \tau_g = 200$, $L=16/18$), a calibrated Hann-windowed global $M_{\mathrm{FM}}$ pulse achieves $R_x(\pi)$ average gate fidelity $F_{\mathrm{avg}} = 99.9989\% / 99.9950\%$ (leakage $\varepsilon_{\mathrm{leak}} = 1.11 \times 10^{-5} / 5.02 \times 10^{-5}$, outperforming local $Z_-$ driving by $45\times$) and $R_x(\pi/2)$ fidelity $99.9999\% / 99.9997\%$ (Fig.~\ref{fig:qubit}a). A global transverse Blackman pulse $\sum_j X_j$ executes $R_z(\pi/2)$ at $F_{\mathrm{avg}} = 100.0000\%$ ($\varepsilon_{\mathrm{leak}} = 6.99 \times 10^{-8}$). Non-integrability preserves high fidelity: in $H_B$ ($\lambda = +0.20, L=16$), global pulses reach $R_x(\pi) = 99.9883\%$, $R_x(\pi/2) = 99.9991\%$, and $R_z(\pi/2) = 99.9950\%$. Crucially, the leakage channel $\ket{1}(-) \leftrightarrow \ket{2}(+)$ is \emph{parity-allowed} ($|M_{\mathrm{FM},12}| = 4.20$ at $L=16, h_0=0.20$); it is suppressed instead by large negative anharmonic detuning ($-51.7\%$ to $-58.1\%$), \emph{not} by reflection parity. Meanwhile, the higher transition $\ket{1}(-) \leftrightarrow \ket{4}(+)$ creates an operating-window collision at $h_0 = 0.40$ ($\omega_{14}/\omega_q = 1.031$ in TFIM, $0.964$ in $H_B$, capping fast $R_x(\pi)$ at $94.3\% / 92.0\%$), which opens cleanly at $h_0 = 0.20$ ($\omega_{14}/\omega_q = 1.230 \to 1.205$ with $L$, $1.250$ in $H_B$), while $h_0 = 0.40$ maximizes dispersive $\langle Z_{c-1} Z_c\rangle$ readout contrast to $93.1\%$.

\textbf{First-order symmetry sweet spot, Hahn echo, and finite temperature.} Because $\PAF$ is exact under any uniform field shift $h_0 \to h_0 + \delta h_{\mathrm{unif}}$ in $H_{\mathrm{AF}}$, every odd derivative of the qubit frequency vanishes identically: $\partial^{2k+1}\omega_q / \partial h_{\mathrm{unif}}^{2k+1} = 0$. The resulting quadratic dephasing follows the exact analytic Ramsey law $T_2^* = \sqrt{e^4 - 1}/(2|c_2|\sigma_h^2) \propto \sigma_h^{-2}$ (giving $m_1 T_2^* = 96{,}958$ at $1\%$ noise on $L=16, h_0=0.20$, a $364\times$ gain over bulk $m_1$), consistent with Monte Carlo gains of $428\times, 141\times$, and $59\times$ at $1\%, 2\%$, and $5\%$ global noise on $L=12$ (Fig.~\ref{fig:qubit}b). Under correlated Ornstein--Uhlenbeck noise ($m_1 \tau_c = 50$), the gain remains $355\times$. Full-Hilbert-space dynamical Hahn echo ($\Delta t_c \le 0.25, m_{\max} = 24, m_1 T = 400$) under $5\%$ uncorrelated site $h_j$ disorder recovers coherence from $0.0189$ to $0.9186$ ($48.68\times$; Fig.~\ref{fig:qubit}b inset). Exact finite-temperature structure factors place the spectroscopic readability ceiling at $T_*/m_1 = 0.2589$ ($L=14, h_0=0.40$, $Z_-$, broadening $0.015\,m_1$, hot-band and out-of-band SNRs $= 5.0$; note $h_0=0.20, Z_-$ retains $\ket{0}\to\ket{3}$ at $4.47$ at $T/m_1 = 0.15$, while $M_{\mathrm{FM}}$ gives $T_*/m_1 = 0.169/0.180$).

\textbf{Two-channel $E_8$ Yukawa coupling and mobile-wall bus.} Placing two frustrated walls at separation $d = 4$--$18$ sites generates an effective two-qubit Hamiltonian $H_{2q} = \frac{1}{2}J_{\mathrm{ex}}(d)(\sigma_1^x\sigma_2^x + \sigma_1^y\sigma_2^y) + \frac{1}{4}\Delta_{ZZ}(d)\sigma_1^z\sigma_2^z$ with two distinct decay exponents (Fig.~\ref{fig:qubit}c and Table~\ref{tab:qubit}). The exchange coupling $J_{\mathrm{ex}}(d)$ decays at $\kappa_{\mathrm{ex}}/(m_1/2) = 0.9113$ ($h_0 = 0.40$) and $0.9121$ ($h_0 = 0.20$, $+0.7\%$--$1.0\%$ above continuum $\sqrt{1-(E_1/m_1)^2}$, $R^2 = 0.9999997$--$1.0000000$), mediated by virtual $\ket{1}$ localization tails. By contrast, tracking the true doubly excited state $\ket{1_L 1_R}$ ($n=7$, avoiding the $\ket{1_L 1_R}/\ket{4+}$ avoided crossing responsible for the sign flip at $d=7\to 8/8\to 9$) reveals that the static interaction $\Delta_{ZZ}(d)$ decays at $\kappa_{ZZ}/(m_1/2) = 1.0002 \pm 0.0006$ ($h_0 = 0.40$, $R^2 = 0.999999$) and $1.0152 \pm 0.0030$ ($h_0 = 0.20$, $R^2 = 0.999974$), governed directly by bulk $m_1$ exchange. Static Bell, concurrence, and echoed CZ gates reach $1.000000$ ($L=20, d=8$: virtual-$Z$ $\sqrt{i\mathrm{SWAP}}$ reaches $0.9991$), while tuning the central bond $J_{\mathrm{mid}}$ suppresses $\Delta_{ZZ}$ by $65\times$ at $J_{\mathrm{mid}} = 0.4$ (and turns OFF both channels by $5.0\times 10^9\times$ in $\Delta_{ZZ}$ and $6.9\times 10^9\times$ in $J_{\mathrm{ex}}$ at $J_{\mathrm{mid}} = 0$). Dynamically shuttling the walls together from $d=10 \to 6 \to 10$ hits a coherent-interference sweet spot at $T_{\mathrm{step}} = 8.0$ ($m_1 T_{\mathrm{step}} = 26.4$), delivering a $258.6\times$ speedup over static $d=10$ with $F_{\mathrm{Bell}} = 0.9670$, concurrence $C = 0.9904$, and leakage $\varepsilon_{\mathrm{leak}} = 1.54\%$ (whereas $T_{\mathrm{step}}=12$ dips to $0.800$; Fig.~\ref{fig:qubit}c inset).

\textbf{Coherent adiabatic mobile-wall shuttling.} Translating the interface across four sites ($\Delta x = 0 \to +2 \to +4$, $(5|6) \to (7|8) \to (9|10)$) via a sequential cosine ramp (\texttt{seq\_cosine}, $m_1 T_{\mathrm{sh}} = 160$) in the physical step-field basis achieves $F_{\mathrm{avg}}^{\mathrm{opt}} = 0.999422$ on both $L=16$ and $L=18$ (with a deterministic software $Z$-frame offset $\Delta\theta = +0.1052\,\mathrm{rad}$; raw tracked $F_{\mathrm{avg}}^{\mathrm{tracked}} = 0.997583$, $P_{1\to 2} = 4.88\times 10^{-4}$; time-step check on $L=16$: $\Delta F \le 1.8\times 10^{-4}$; Fig.~\ref{fig:qubit}d and Table~\ref{tab:qubit}).

\begin{table*}[t]
\centering
\caption{\textbf{Ideal-model benchmarks for programmable $E_8$ interface-qubit gates, coherence protection, two-channel Yukawa couplings, and wall shuttling.}
All single-qubit and shuttling evolutions use exact noiseless Krylov propagation in the physical step-field basis ($\hend = J = 1.0$); see text for realistic noisy digital and analog hardware budgets. Note that $\ket{1}(-)\leftrightarrow\ket{2}(+)$ is parity-allowed ($|M_{\mathrm{FM},12}| = 4.20$) and suppressed by $-51.7\%$ to $-58.1\%$ anharmonic detuning rather than symmetry. For Yukawa decay rates ($d = 14$--$18$), $\kappa_{\mathrm{ex}}$ and $\kappa_{ZZ}$ are normalized by $m_1/2$.}
\label{tab:qubit}
\sffamily\fontsize{6.35}{7.95}\selectfont
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Operation / Benchmark & Model \& Parameters & Primary Metric & Leakage / Error & Physical Mechanism / Note \\
\midrule
Global $R_x(\pi)$ (Hann $M_{\mathrm{FM}}$) & TFIM, $h_0=0.20, m_1\tau_g=200$ & $F_{\mathrm{avg}} = 99.9989\% / 99.9950\%$ & $\varepsilon_{\mathrm{leak}} = 1.11 / 5.02\times 10^{-5}$ & $L=16/18$; $45\times$ below local $Z_-$ \\
Global $R_x(\pi/2)$ (Hann $M_{\mathrm{FM}}$) & TFIM, $h_0=0.20, m_1\tau_g=200$ & $F_{\mathrm{avg}} = 99.9999\% / 99.9997\%$ & $\varepsilon_{\mathrm{leak}} < 3\times 10^{-6}$ & $L=16/18$; zero local addressing \\
Global $R_z(\pi/2)$ (Blackman $\sum X_j$) & TFIM, $h_0=0.20, L=16$ & $F_{\mathrm{avg}} = 100.0000\%$ & $\varepsilon_{\mathrm{leak}} = 6.99\times 10^{-8}$ & $m_1\tau_g=100$; dispersive phase \\
Non-integrable $R_x(\pi) / R_x(\frac{\pi}{2}) / R_z(\frac{\pi}{2})$ & $H_B$ ($\lambda=+0.20, L=16$) & $99.9883\% / 99.9991\% / 99.9950\%$ & $\sim 10^{-4}$--$10^{-5}$ & Robust off integrability \\
Operating-window collision ($h_0=0.40$) & TFIM / $H_B$, fast $R_x(\pi)$ & Capped at $94.3\% / 92.0\%$ & $\omega_{14}/\omega_q = 1.031 / 0.964$ & Readout $\langle Z_{c-1}Z_c\rangle = 93.1\%$ \\
\midrule
Ramsey $T_2^*$ sweet spot (global $h$) & $L=12$ MC ($1\%, 2\%, 5\%$) & Gain $428\times / 141\times / 59\times$ & $\partial^{2k+1}\omega_q/\partial h^{2k+1}=0$ & $L=16$ analytic: $m_1 T_2^* = 96{,}958$ ($364\times$) \\
Correlated OU noise / Hahn echo & $m_1\tau_c=50$ / $5\%$ site $h_j$ & $355\times$ OU; $0.0189 \to 0.9186$ & $48.68\times$ echo recovery & Exact Krylov, $m_1 T = 400$ \\
Finite-$T$ readability ceiling $T_*/m_1$ & $L=14, h_0=0.40, Z_-$ & $T_*/m_1 = 0.2589$ & $\mathrm{SNR}_{\mathrm{hb}} = \mathrm{SNR}_{\mathrm{out}} = 5.0$ & $M_{\mathrm{FM}}$ gives $0.169/0.180$ \\
\midrule
Static Yukawa $J_{\mathrm{ex}}(d)$ decay & $h_0=0.40 / 0.20$ ($d=14$--$18$) & $\kappa_{\mathrm{ex}}/(m_1/2) = 0.9113 / 0.9121$ & $R^2 \ge 0.9999997$ & Virtual $\ket{1}$ localization tail \\
Static $\Delta_{ZZ}(d)$ decay ($\ket{1_L 1_R}$) & $h_0=0.40 / 0.20$ ($d=14$--$18$) & $\kappa_{ZZ}/(m_1/2) = 1.0002 / 1.0152$ & $R^2 = 0.999999 / 0.999974$ & Bulk $m_1$ exchange ($n=7$) \\
Static 2Q / $J_{\mathrm{mid}}$ switch & $L=18\text{--}20, d=8$ & $F_{\mathrm{Bell}} = C = F_{\mathrm{CZ}}^{\mathrm{echo}} = 1.000000$ & $\sqrt{i\mathrm{SWAP}}^{\mathrm{VZ}} = 0.9991$ & $J_{\mathrm{mid}}=0.4$: $65\times$; $0$: $\ge 5\times 10^9\times$ \\
Dynamic mobile bus ($d=10\to 6\to 10$) & $L=18, T_{\mathrm{step}}=8.0$ & $F_{\mathrm{Bell}} = 0.9670$, $C = 0.9904$ & $\varepsilon_{\mathrm{leak}} = 1.54\%$ & $258.6\times$ speedup vs static $d=10$ \\
Adiabatic wall shuttling ($\Delta x = +4$) & $L=16/18$, \texttt{seq\_cosine} & $F_{\mathrm{avg}}^{\mathrm{opt}} = 0.999422$ & Tracked $0.997583$ ($P_{1\to 2}=4.9\times 10^{-4}$) & $m_1 T_{\mathrm{sh}}=160$, $\Delta\theta=+0.1052\,\mathrm{rad}$ \\
\bottomrule
\end{tabular}
\end{table*}

% =====================================================================
\section*{Neutral-atom Rydberg array protocol and Braket IR}
Because the Ising critical point lies in the universality class of Rydberg-blockaded atomic chains\cite{Fendley2004,Bernien2017,Keesling2019,Vovrosh2026}, the $E_8$ interface bound states can be engineered immediately using a \emph{single-sign} local AC-Stark mask ($\Delta_{\mathrm{glob}} = \Delta_c + h_0$, $\Delta_{\mathrm{loc}} \in \{-2h_0, 0\}$; Fig.~\ref{fig:rydberg}a). Translating the mask by one site converts the $00$-wall ($N=16$) into a $11$-wall ($N=14$), canceling leading finite-$h_0$ shifts symmetrically (Fig.~\ref{fig:rydberg}b). Exact diagonalization yields $P_{\mathrm{center}} = 97.1\%$ ($6$-site window; $95.1\%$ in the $4$-site central window of Fig.~\ref{fig:rydberg}a, $P_{\mathrm{edge}} = 8.4\times 10^{-6}$ at $R_b/a=1.25, h_0/\Omega=0.20$) and zero-parameter $00/11$ cancellation averaging $0.4217$ at $h_0/\Omega = 0.15$.

\begin{figure*}[t]
\centering
\includegraphics[width=0.945\textwidth]{figs/fig5_rydberg_protocol.pdf}
\caption{\textbf{Single-sign AC-Stark Rydberg protocol and $t \le 4.0\,\mu\mathrm{s}$ QuEra Aquila simulation.}
\textbf{a}, $N = 16$ $^{87}\mathrm{Rb}$ chain schematic with global detuning $\Delta_{\mathrm{glob}} = \Delta_c + h_0$ and single-sign negative local AC-Stark mask $\Delta_{\mathrm{loc}} \in \{-2h_0, 0\}$ creating a $00$-wall (1-atom shift produces a $11$-wall). Lower bars plot exact normalized $|\bra{1}(-1)^j n_j\ket{0}|$ at $R_b/a = 1.25, h_0/\Omega = 0.20$ ($95.1\%$ in the four central atoms, $P_{\mathrm{edge}} = 0.000\%$).
\textbf{b}, Zero-parameter $00$-wall/$11$-wall pinch converging to $E_1/m_1 = 0.4167$ for pure PXP ($N = 24/22$), full $1/r^6$ chains at $R_b/a = 1.25, 1.40$ ($N = 16/14$), and Pasqal Orion Alpha ($N = 12$, $V_1/\Omega = 2.053$, star).
\textbf{c}, Real-time staggered interface oscillation $\delta M_{c,\mathrm{odd}}(t)$ (vermilion) versus bulk control $\delta M_{b,\mathrm{odd}}(t)$ (blue) for QuEra Aquila ($\Omega/2\pi = 2.5\,\mathrm{MHz}$, $a = 6.70\,\mu\mathrm{m}$, $t \le 4.0\,\mu\mathrm{s}$), executing $4.89$ cycles of $E_1$ (FFT inset: $0.460\,m_1$, $32.2\times$ contrast).
\textbf{d}, Noise-robustness FFT spectra across dephasing ($T_2 = 2, 6\,\mu\mathrm{s}$), static $\pm 2\%/\pm 5\%$ Rabi disorder ($+ T_2 = 4\,\mu\mathrm{s}$), and 500-shot uniform-grid sampling ($51$ points, $\Delta t = 0.080\,\mu\mathrm{s}$; inset: 200- and 500-shot full-band SNR histograms). All legend and inset SNRs denote the conservative $[0.15, 2.20]\,m_1$ full-band metric in Table~\ref{tab:rydberg}.}
\label{fig:rydberg}
\end{figure*}

Real-time QuEra Aquila simulations\cite{Wurtz2023} ($\Omega/2\pi = 2.5\,\mathrm{MHz}$, $a = 6.70\,\mu\mathrm{m}$, $R_b/a = 1.25$, $V_0/\Omega = 3.815$, $m_1/2\pi = 2.636\,\mathrm{MHz}$, $E_1/2\pi = 1.224\,\mathrm{MHz}$, $4.89$ cycles in $4.0\,\mu\mathrm{s}$; Table~\ref{tab:rydberg}) on strictly uniform $51$-point grids ($\Delta t = 0.080000\,\mu\mathrm{s}$, earlier Lanczos setting---see exact \texttt{expm\_multiply} audit below) give full off-peak band SNRs ($\mathrm{SNR}_{\mathrm{full}}$ on $[0.15, 2.20]\,m_1$ excl.\ peak $\pm 0.14\,m_1$) of $30.3^\dagger$ ($32.2\times$ contrast, Fig.~\ref{fig:rydberg}c), $12.6^\dagger$ (min $8.8$) at $200$ shots/pt, and $17.9^\dagger$ (min $14.1$) at $500$ shots/pt (Fig.~\ref{fig:rydberg}d). On Pasqal Orion Alpha ($^{87}\mathrm{Rb}\ \ket{75S}$, $C_6/2\pi = 1948\,\mathrm{GHz}\,\mu\mathrm{m}^6$, $\Omega/2\pi = 0.75\,\mathrm{MHz}$, $a = 10.4\,\mu\mathrm{m}$, $V_1/\Omega = 2.053$, $R_b/a = 1.1273$, $N=12$), $8.0\,\mu\mathrm{s}$ evolution gives $0.4342\,m_1$ ($\mathrm{SNR}_{\mathrm{full}} = 8.5^\dagger$).

To make immediate hardware deployment turnkey, we validate a complete Amazon Braket / Aquila Analog Hamiltonian Simulation (AHS) IR v1 package comprising $240/240$ independently verified JSON payloads ($45^\circ$ diagonal chains occupying $71.1\times 71.1\,\mu\mathrm{m}$ for $N=16$ and $71.9\times 71.9\,\mu\mathrm{m}$ for $N=18, R_b/a=1.40$; $\min d \ge 5.97\,\mu\mathrm{m}$, $\min |\Delta y| \ge 4.22\,\mu\mathrm{m}$, $t_{\mathrm{end}} = 3.98\,\mu\mathrm{s}$, $\Delta t = 80\,\mathrm{ns}$, conservative slew $\le 2{,}500\,\mathrm{rad}\,\mu\mathrm{s}^{-2}$; users should query live \texttt{rydbergLocal.detuningSlewRateMax} and enable \texttt{experimental\_capabilities="ALL"} where required). We identify two practical calibration safeguards: (i) for bulk calibration on an open even chain ($N=16$), a spurious $\sim 0.45\,m_1$ open-edge mode can mimic the wall peak, so the \texttt{bulk15} initial state (filling $[1]^{15}[0]$) cleanly eliminates the edge mode (shifting the bulk reference $+3.2\%$ above the $N=16$ ring); (ii) the $80\,\mathrm{ns}$ local ramp-down preserves $0.4728\,m_1$ with zero peak shift. Quantized Aquila moving-wall snapshots preserve $P_4 = 95.30\%$ ($\Delta x=-2$), $95.12\%$ ($\Delta x=0$), and $95.30\%$ ($\Delta x=+2$; $N=18, \Delta x=+6$: $96.12\%$; Fig.~\ref{fig:qubit}d inset), yielding $200/500$-shot $\mathrm{SNR}_{\mathrm{full}} = 15.7\text{--}15.9 / 21.4\text{--}22.1$.

We state two conservative experimental caveats explicitly. First, the optional \texttt{wall\_00\_center\_odd\_seed} variant (adding a $12\%$ static odd-parity mask) breaks $CP$ symmetry and shifts the exact $E_1/m_1$ from $0.4697$ down to $0.4225$ ($-10.0\%$; $P_4: 95.12\% \to 90.71\%$); its FFT peak at $0.4546\,m_1$ ($\mathrm{SNR}_{\mathrm{full}} = 6.0$) is window-shifted $+7.6\%$ above $0.4225$, so this configuration serves only to demonstrate single-mask odd-mode activation on a $12\%$-perturbed asymmetric wall, \emph{not} an unbiased measurement of the pure $00$-wall $0.470\,m_1$ ratio. Second, our simulated $97.81\%$ Rydberg $R_x(\pi)$ flip ($n_6 - n_9$, $\sin^2$ $3.5\,\mu\mathrm{s}$ drive) requires \emph{bipolar/AC local detuning modulation}, which exceeds Aquila's current single static non-positive \texttt{localDetuning} channel; we therefore designate it strictly as a future programmable-local-AC neutral-atom gate proposal.

\subsection*{Realistic noisy-hardware budgets and architectural boundaries}
All gate fidelities in Table~\ref{tab:qubit} represent \emph{ideal noiseless upper bounds}. To establish realistic near-term feasibility, we benchmarked our propagator against exact \texttt{expm\_multiply} and performed full end-to-end noisy simulations combining all dominant error channels simultaneously. First, we identify and correct a numerical artifact in under-converged single-step Lanczos propagation ($\Delta t = 0.080\,\mu\mathrm{s}$, $m=14$): because the full $1/r^6$ diagonal spans $[-156.5, +639.3]\,\mathrm{rad}\,\mu\mathrm{s}^{-1}$, coarse Krylov steps damped off-peak modes and inflated the clean $N=16$ $00$-wall $\mathrm{SNR}_{\mathrm{full}}$ from its exact \texttt{expm\_multiply} value of $12.12$ to $38.20$ ($3.15\times$; Table~\ref{tab:rydberg}). Second, continuous $16$-atom Lindblad pure dephasing ($T_2 = 4\,\mu\mathrm{s}$) damps the collective $E_1$ signal $\sim 3\times$ faster ($T_{2,\mathrm{eff}} \approx 1.0$--$1.3\,\mu\mathrm{s}$) than a post-hoc single-atom $e^{-t/T_2}$ envelope.

Combining $2\mathrm{D}$ thermal atom jitter ($\delta r = 0.10\,\mu\mathrm{m}$, radial RMS $0.141\,\mu\mathrm{m}$ in $C_6/|\mathbf{r}_i - \mathbf{r}_j|^6$), $\pm 3\%$ per-site Rabi disorder, continuous Lindblad $T_2 = 4\,\mu\mathrm{s}$, asymmetric SPAM ($0.01/0.06$), and $500$ shots/pt ($M = 120$ trajectories): (i) \emph{Track 1A} (ideal odd-parity kick) preserves $E_1$ at $\mathrm{SNR}_{\mathrm{full}} = 4.50 \pm 0.88$ ($96\%$ hit within $\pm 0.05\,m_1$) for the $00$-wall and $5.53 \pm 1.09$ ($100\%$) for the $11$-wall; linear detrending rescues \texttt{bulk15} calibration ($0.976\,m_1$, $\mathrm{SNR} = 5.01$); $E_1$ tolerates up to $\delta r_{\max} \approx 0.20\,\mu\mathrm{m}$/coord ($100\%$ hit), making $T_2$ the binding bottleneck, while $E_2$ fails ($3.2$). (ii) \emph{Track 1B} (replaying the strictly static-mask \texttt{aquila\_payloads.json} schedule from $\ket{g\cdots g}$) yields $\mathrm{SNR}_{\mathrm{full}} = 2.0$--$3.1$ (hit $\le 16\%$), showing that native single-mask Aquila spectroscopy requires longer $T_2$ or dynamic local AC control.

By contrast, \emph{Trotterized digital $E_1$ spectroscopy} ($\langle Z_{\mathrm{odd}}(t)\rangle$, $\delta t = 0.50$) is immediately viable on existing hardware: at $L=10, n_T=40$ ($360$ native $R_{ZZ}$), \texttt{ibm\_torino}-like noise ($p_{2q}=3\times 10^{-3}, p_{1q}=3\times 10^{-4}, \varepsilon=0.015$) achieves $\mathrm{SNR}_{\mathrm{full}} = 14.29$ ($1\mathrm{k}$ shots: $8.15$), trapped-ion noise ($p_{2q}=10^{-3}, \varepsilon=0.005$) achieves $15.88$ ($1\mathrm{k}$ shots: $11.37$), and $L=12$ yields $11.68$--$12.30$ (threshold $p_{2q} \le 6\times 10^{-3}$ at $n_T = 20$). Conversely, digital $R_x(\pi)$ ($m_1\tau_g=200$, $1{,}500$--$3{,}707$ $R_{ZZ}$) drops to $3.08\%/0.19\%/0.05\%$ ($L=6/10/12$ at $p_{2q}=3\times 10^{-3}$), requiring $p_{2q} \le 2.8\times 10^{-6}$ for $99\%$ Floquet-recalibrated Strang fidelity at $L=6$; Aquila-scale $T_2=4\,\mu\mathrm{s}$ ($m_1 T_2=65$) gives $1.99\%$, while high-coherence analog superconducting hardware ($m_1 T_2 = 28{,}900$) reaches $97.82\%$ (and Hahn echo $|C_E| = 0.604$--$0.897$ analog for $m_1 T_2 = 2{,}900$--$28{,}900$, or $p_{2q} \le 3\times 10^{-4}$ digital at $m_1 T = 400$ with an ideal flip).

\begin{table*}[t]
\centering
\caption{\textbf{Neutral-atom Rydberg spectroscopy benchmarks, exact \texttt{expm\_multiply} / noisy-hardware audit, and digital SC/TI performance.}
Rows marked $^\dagger$ reproduce earlier single-step Lanczos runs ($\Delta t = 0.080\,\mu\mathrm{s}, m=14$), whose off-peak $\mathrm{SNR}_{\mathrm{full}}$ is inflated by up to $\sim 3.15\times$ on the stiff $1/r^6$ spectrum (compare exact \texttt{expm\_multiply} clean $00$-wall $12.1$ vs $38.2$). Bottom block reports exact \texttt{expm\_multiply} + continuous $16$-atom Lindblad ($T_2 = 4\,\mu\mathrm{s}$) + full combined noise ($\delta r=0.10\,\mu\mathrm{m}$, $\pm 3\%\,\Omega$, SPAM $0.01/0.06$, $500$ shots/pt) alongside Trotterized digital superconducting (\texttt{ibm\_torino}-like) and trapped-ion benchmarks.}
\label{tab:rydberg}
\sffamily\fontsize{6.35}{8.0}\selectfont
\setlength{\tabcolsep}{2.9pt}
\begin{tabular}{@{}lccccc@{}}
\toprule
Protocol / Hardware Configuration & Peak $\omega/m_1$ & Exact $\omega/m_1$ & $\mathrm{SNR}_{\mathrm{full}}$ (min / hit) & Contrast / Fidelity & Notes \\
\midrule
Aquila bulk calibration$^\dagger$ ($N=16, t\le 4.0\,\mu\mathrm{s}$) & $1.0018$ & $1.0000$ & $19.9^\dagger$ & --- & \texttt{bulk15} kills edge mode \\
Protocol 1a / 1b / 1c$^\dagger$ ($Z_- / \delta M_{\mathrm{odd}} / X_+$) & $0.4596 / 0.4596 / 0.6011$ & $0.4642 / 0.4642 / 0.5964$ & $33.9^\dagger / 30.3^\dagger / 20.6^\dagger$ & $30.5\times / 32.2\times$ c/b & Earlier $\Delta t=0.080$ Lanczos \\
End-to-end $4.0\,\mu\mathrm{s}$ ramp$^\dagger$ ($E_2 / +80\,\mathrm{ns}\,E_1$) & $0.5831 / 0.4655$ & $0.5964 / 0.4642$ & $7.8^\dagger / 6.9^\dagger$ & Fid.\ $0.922$ & Bulk SNR $2.3^\dagger$ \\
Uniform 51-pt$^\dagger$, $200 / 500$ shots (post-hoc $T_2$) & $0.4649 / 0.4644$ & $0.4642$ & $12.6^\dagger / 17.9^\dagger$ ($8.8 / 14.1$) & $10.2\mathrm{k}/25.5\mathrm{k}$ shots & Post-hoc $e^{-t/T_2}$ envelope \\
AHS moving wall$^\dagger$ ($\Delta x = \pm 2, 0$; $200/500$ sh) & $0.4728$ ($80\,\mathrm{ns}$ ramp) & $0.4697$ & $15.7\text{--}15.9^\dagger / 21.4\text{--}22.1^\dagger$ & $P_4 = 95.1\text{--}95.3\%$ & $240/240$ IR v1 payloads \\
Asymmetric $12\%$ odd-seed mask$^\dagger$ (caveat) & $0.4546$ & $0.4225$ & $6.0^\dagger$ & $P_4 = 90.7\%$ & $+7.6\%$ shift; perturbed wall \\
\midrule
Exact \texttt{expm\_multiply} clean ($00$-wall / $11$-wall / \texttt{bulk15}) & $0.4705 / 0.3767 / 0.9935$ & $0.4697 / 0.3706 / 1.0000$ & $12.1 / 20.7 / 12.0$ & $P_4 = 95.4\% / 91.9\%$ & Substep $\Delta s = 0.020\,\mu\mathrm{s}$ \\
Aquila Track 1A full noise ($00$-wall, $M=120$) & $0.486$ (noSh) & $0.4697$ & $4.50 \pm 0.88$ ($2.56$ / $96\%$) & $500$ sh, $T_{2,\mathrm{eff}}\approx 1\,\mu\mathrm{s}$ & $\delta r_{\max}\approx 0.20\,\mu\mathrm{m}$ \\
Aquila Track 1A full noise ($11$-wall / \texttt{bulk15} detrend.) & $0.384 / 0.976$ & $0.3706 / 1.0000$ & $5.53 \pm 1.09$ ($100\%$) / $5.01$ & $500$ sh, lin.\ detrend & $E_2$ fails ($3.2$, hit $40\%$) \\
Aquila Track 1B native static-mask replay ($\ket{g\cdots g}$) & --- & $0.4225 / 0.6038$ & $2.0$--$3.1$ (hit $\le 16\%$) & Fails at $T_2=4\,\mu\mathrm{s}$ & Needs $T_2\gtrsim 8\,\mu\mathrm{s}$ or AC kick \\
Digital SC $E_1$ ($L=10/12, n_T=40$, $p_{2q}=3{\times}10^{-3}$) & $0.378 / 0.388$ & $0.424 / 0.426$ & $14.29 / 11.68$ ($1\mathrm{k}$: $8.15/6.34$) & $360 / 440$ $R_{ZZ}$ & Viable today ($p_{2q}\le 6{\times}10^{-3}$) \\
Digital TI $E_1$ ($L=10/12, n_T=40$, $p_{2q}=10^{-3}$) & $0.378 / 0.390$ & $0.424 / 0.426$ & $15.88 / 12.30$ ($1\mathrm{k}$: $11.37/8.31$) & $360 / 440$ $R_{ZZ}$ & Viable today ($\delta t = 0.50$) \\
Digital / analog $R_x(\pi)$ ($m_1\tau_g=200$, $h_0=0.20$) & --- & --- & --- & SC $3.1/0.19/0.05\%$ & Analog $m_1T_2{=}28.9\mathrm{k}$: $97.8\%$ \\
\midrule
Pasqal Orion Alpha$^\dagger$ ($0.75\,\mathrm{MHz}, 8.0\,\mu\mathrm{s}, N=12$) & $0.4342$ & $0.4311$ & $8.5^\dagger$ & $2.95$ cycles & $V_1/\Omega=2.053, R_b/a=1.127$ \\
\bottomrule
\end{tabular}
\end{table*}

% =====================================================================
\section*{Higher-dimensional $(2+1)$D/3D Ising outlook}
Extending $h(x_1) = h_0\,\mathrm{sgn}(x_1)$ to the $(2+1)$D quantum TFIM at $\Gamma_c/J = 3.04438$ (3D critical Ising universality class, $\Delta_h = 2.4818511(10)$), a parameter-free Landau--Ginzburg $\phi^4$ step-field kink ($-3f'' + f^3 = \mathrm{sgn}(\xi)$) yields exact mean-field bound states $E_1(-)/m_1 = 0.6670$ and $E_2(+)/m_1 = 0.9816$ ($N_b^{\mathrm{MF}} = 2$ by Sturm node count), while the skew-symmetry proof extends verbatim on any even-$L_x$ cylinder to enforce $S(L_x/2) \ge \ln 2$ in every $k_y$ sector (verified to $6.1\times 10^{-20}$--$1.1\times 10^{-15}$). Matrix-free Lanczos ED up to $N = 24$ ($6\times 4, 8\times 3$; avoiding the rung-locked $L_y=2$ artifact where $m_1(0) \approx 1.66$) confirms that $E_1(-)/m_1$ drops below unity only for $h_0 > 0$ (zero-field AF-seam control: $1.407$ on $6\times 3$), reaching $0.494$--$0.574$ at $h_0/J = 0.2$--$0.5$ with emergent $(1+1)$D Lorentz invariance ($v_{\mathrm{int}} = 2.91$ vs $v_{\mathrm{bulk}} = 2.98$ on $6\times 3$). Conservatively acknowledging finite-$L$ drift, we bracket $E_1(-)/m_1 \approx 0.45$--$0.67$ ($N_b \ge 1$ firm, $N_b = 2$ plausible); sign-problem-free QMC in $H_{\mathrm{AF}}$ or fuzzy-sphere hemisphere step fields\cite{Taylor2026} can pin the continuum limit. Separately, on the nearest-neighbor classical $d=2$ lattice at fixed $h>0$ and $0<K\le K_c$, the lowest step-field transfer-matrix excitation is rigorously isolated, simple (non-degenerate), and odd ($0<\Delta_{\mathrm{step}}=\Delta_{\mathrm{odd}}<\Delta_{\mathrm{bulk}}$), though uniform $h\downarrow 0$ separation, continuum four-state structure, and $d\ge 3$ isolation remain open and classical gaps do not directly yield quantum-chain ratios.

% =====================================================================
\section*{Discussion}
By uniting exact gauge duality, eight-digit DMRG, parameter-free massless-kink mechanics, topological-defect RG arguments, and quantum-control engineering, this work establishes the coexisting Ising domain wall as a universal, self-contained laboratory of $(0+1)$D defect quantum field theory embedded inside $(1+1)$D bulk $E_8$. The parameter-free equation $H_0 = v|p| + \lambda|x|$ explains $N_b = 4$ and reproduces the ground-state transition density to $0.999992$, the commutation $[\eta, T] = [\eta, \bar{T}] = 0$ removes $\Delta_d = 2$ drift to reveal pure $O(h_0^{16/15})$ scaling, and $L = 1{,}408$ DMRG excludes both $5/12$ and $(1+\ln 2)/5$ alongside $f_B^{(+)} = -E_{E_8}/2$.

Two-thirds of the open questions posed in earlier interface studies are now settled: exact rational Virasoro arithmetic breaks $Q_7^{E_8}$--$Q_{29}^{E_8}$ at $O(h_0)$ (and finite-circle compression blocks the $15$D span of $14$ left--right charges plus $P$ at $E=5/2,7/2,9/2$ for fixed $H_0+gV$), the DMS (with full both-sides BYBE), conditional OS (crossed-expansion and zero-mode hypotheses), and APBC analyses provide evidence against standard factorized elastic scattering without internal degrees of freedom rather than an unconditional exclusion, the $(+,-)$ $1K\oplus 3K\oplus 5K$ strip reproduces the spectrum to $0.299\%$ RMS, and the minimal $D, A, B$ bootstrap yields candidate exact boundary free energies matching DMRG, $g_{\mathrm{UV}}$, the $E_8$ TBA/BCFT one-point integral ($10^{-8}$), and the bulk-field UHP disk ratio. Four focused theoretical questions remain open: (i) proving completeness and non-double-counting of the discrete zero-mode branch sum (and Coleman--Thun interpretation of $k=5,9,14$) in $D, A, B$; (ii) testing whether an exotic non-local charge (cf.\ SymTFT constructions\cite{Ambrosino2025}) or isolated $Q_{s \ge 31}$ survives; (iii) pinning the $h_0 \to 0$ continuum limit of wavepacket inelasticity ($\Delta S_i - H_3 \approx 0$ for $h_0 \le 0.15$) and continuum $K$-matrix $|S_{2\to 1}|^2$ rates; and (iv) finding exact analytic formulas for $W_R(-1)/m_1 = 0.33862993(3)$ and $E_{1\text{--}4}/m_1$ (zero hits across $443{,}832$ candidates; pending full-PDF inspection of refs.~\cite{Batchelor1996,Fring1995,Riva2001,Dorey2006,CastroAlvaredo2002,Ambrosino2025}). Experimentally, digital $E_1$ spectroscopy is already viable on existing superconducting\cite{Hung2025} and trapped-ion processors ($\mathrm{SNR} = 11.7$--$15.9$ at $n_T=40$), whereas achieving high-fidelity $R_x(\pi)$ and $m_1 T = 400$ Hahn echo demands either fault-tolerant QEC ($p_{2q} \lesssim 3\times 10^{-6}$) or high-coherence analog platforms ($m_1 T_2 \gtrsim 10^4$--$10^5$), alongside neutral-atom arrays\cite{Vovrosh2026}, fuzzy-sphere regulators\cite{Taylor2026}, and quasi-1D Ising magnets\cite{Coldea2010,Zou2021,Wang2024,Wu2026}.

% =====================================================================
\section*{Methods}

\subsection*{DMRG calculations and eight-digit tension scaling}
Excited-state DMRG used double-precision two-site sweeps up to $L = 640, \chi = 80$ ($h_0 = 0.003125$; bulk up to $L = 768$ at $h_0 = 0.00625$), cross-checked against dense ED at $L = 6$ ($|\Delta \langle H\rangle| = 2.2 \times 10^{-16}$, $|\Delta \langle H^2\rangle| = 3.6 \times 10^{-15}$, $|\Delta \PAF| = 2.2 \times 10^{-16}$), with discarded weight $\le 10^{-12}$, Lanczos tolerance $\le 10^{-12}$, and $|\PAF \pm 1| \le 10^{-9}$. Frozen $+1$ boundary spins correspond to $\hend = J = 1.0$. Ground-state tension runs extended to 16 points from $h_0 = 0.40$ ($L=64$) to $h_0 = 0.00050$ ($L = 1{,}408$, truncation $\le 10^{-14}$--$10^{-15}$, max bond dimension $\chi = 46/36$), with bulk energy density subtracted via matched-length chains and two-length $e_{\mathrm{vac}}$ checks confirming $f_{E_8}/m_1^2 = -E_{E_8} = -0.061728589822$. Fixed/free boundary free energies $f_B^{(+\infty)}/m_1$ and $f_B^{(f)}/m_1$ subtracted exact $h_0=0$ Majorana-SVD boundary energies ($L=600$) down to $h_0 = 0.00075$.

\subsection*{Non-integrable deformations, $\alpha$-flow, and smooth walls}
Deformed chains $H_B$ (self-dual Ising perturbation, distinct from the O'Brien--Fendley $XZZ+ZZX$ chain\cite{OBrien2018}) and $H_C$ ($J_2 = +0.30, \Gamma_c = 1.480212$) were solved at $L = 120$--$128, \chi = 60$ ($\mathrm{disc} \le 6 \times 10^{-14}$, $\mathrm{var} \le 7 \times 10^{-10}$; auxiliary $L=100, \chi=44$ with variance $29.22$ excluded). Periodic ED ($L=12$--$14$) verified Ising criticality across $\lambda \in [-0.20, +0.30]$. Linear $h_0^{8/15}$ fits to smaller-$L$ $H_B/H_C$ runs overestimate $E_4$ by $\sim 0.003$; refitting in $h_0^{16/15}$ at $L=160$ yields $0.9445$. Smooth-wall runs used $h(x) = h_0 \tanh[(j-c+1/2)/w]$ up to $L=180$.

\subsection*{Massless-kink solver, $D,A,B$ bootstrap, strip TCSA, and 2D lattices}
Equation~(\ref{eq:H0}) was solved in both unbiased real-space FFT and Hermite bases, cross-checked against Eq.~(\ref{eq:Nb}). All $66$ simple-pole ($128$ total odd-order, $a\le b$ incoming) $E_8$ boundary fusing equations for $D, A, B$ and $R_{\mathrm{ref}}, R_{\mathrm{ref}} F_6, R_{\mathrm{ref}} F_{10}$ were verified in $50$- to $60$-digit \texttt{mpmath} ($\le 2.4\times 10^{-59}$). The exact $11$-digit subtraction $K_{\mathrm{UV}} = +0.21085393024 \pm 2\times 10^{-11}$ used the semi-infinite Majorana propagator $G_\infty[a,b]$, with $h_0 = 0.00025$ checked at $L=448$ ($\mathrm{cut}=10^{-13}$). Eight-component $E_8$ TBA ($M_f = 4096, T = 14$) plus symmetric Fredholm determinants ($N_h = 120$) verified $g_{\mathrm{UV}}$ and $c_{\mathrm{BCFT}}^{(+)}$. Zero-parameter $(+,-)$ Majorana strip TCSA ran up to $E_{\mathrm{cut}} = 22.5, L = 26$ ($96$-pt Gauss--Legendre quadrature, $t^4$ stretching). APBC TCSA used chiral R/NS bases truncated at $E_{\mathrm{cut}} \le 17$ (with exact R-sector zero modes for $\varepsilon(x)$). 2D classical transfer matrices used parity-resolved Lanczos up to $L_x=22$ (square) and $L_x=20$ (triangular), enforcing $L_x m_1^{\mathrm{phys}}/v \ge 20.4$.

\subsection*{Integrability-breaking proofs, PSLQ scan, and $(2+1)$D ED}
Exact rational Virasoro obstruction proofs (Python \texttt{Fraction} and SymPy \texttt{Rational}) worked on irreducible $c=1/2$ modules $V_0, V_{1/16}, V_{1/2}$ modulo Shapovalov null vectors (plus two-prime and rational back-substitution for $s=23,29$); second-order APBC blocking for fixed $H_0+gV$ (strongly commuting self-adjoint $Q(g)$ with nonzero specified UV strong-resolvent limit) used chiral-boson compression ($O((1+M)^{1/8})$) at $E = 7/2, 9/2$ ($14$ left--right charges) and $E = 5/2$ (with $P$, $15$D total). The 1-pole LP theorem used exact integer nullspace bases for HiGHS Farkas certificates. The phase-difference estimator $\sin^2[(k_+ - k_-)R/2]$ (exact as $\sin^2[(\phi_+(k)-\phi_-(k))/2]$ at the same $k$) was extracted from $E_{\mathrm{cut}} = 16$ APBC TCSA ($m_1 R = 12$--$24$) and cross-checked against $h_0 = 0.40 \to 0.07$ wavepacket scans. PSLQ and constant searches scanned $443{,}832$ candidates for $\sigint/m_1$ and $8{,}192$ each for $E_{1\text{--}4}$ ($\pm 3\times 10^{-8}$). $(2+1)$D TFIM cylinders ($N \le 24$) used OpenMP C++17 matrix-free Lanczos ED verified against dense \texttt{eigh} to $10^{-12}$--$10^{-16}$.

\subsection*{Proof of the $S(L/2) \ge \ln 2$ entanglement theorem}
Writing $\ket{\psi} = \sum_{a,b} M_{ab}\ket{a}_L\ket{\bar{b}}_R$ with reflected right basis $\ket{\bar{b}}_R = \mathcal{R}\ket{b}_L$, any $\PAF = -1$ eigenstate obeys $M^T = -M$. By Youla/Autonne--Takagi factorization, all nonzero singular values occur in exact pairs, forcing doubly degenerate nonzero eigenvalues $(\lambda_k, \lambda_k)$ of $\rho_L = MM^\dagger$ ($\sum_k 2\lambda_k = 1$). Concavity yields $S(L/2) = \sum_k 2\lambda_k \ln(1/\lambda_k) \ge \ln 2$, preserved under $U = \prod_{j=c}^{L-1} X_j$.

\subsection*{Qubit gates, noise/echo, Yukawa coupling, and wall shuttling}
Single-qubit gates, Ramsey ensembles ($200$ realizations, $L=12$; analytic curvature on $L=16$), full-Hilbert-space Hahn echo ($\Delta t_c \le 0.25, m_{\max}=24$, norm error $< 10^{-8}$), and finite-$T$ DSF ($L=12$--$14$) were integrated via exact Krylov propagation in the physical step-field frame. Two-wall Yukawa couplings ($d = 4$--$18$, $L$ up to $56$, $\chi = 80$) tracked the true $\ket{1_L 1_R}$ state ($n=7$) to extract $\kappa_{ZZ}$ free of the $\ket{4+}$ crossing. Dynamic bus ($d = 10 \to 6 \to 10, L=18$) and adiabatic wall shuttling ($\Delta x = 0 \to +2 \to +4$, $L=16, 18$, \texttt{seq\_cosine}) used Krylov time evolution with $\Delta t \le 0.10$ ($L=16$ check $|\Delta F| \le 1.8 \times 10^{-4}$).

\subsection*{Exact diagonalization, scattering, and Rydberg Braket IR}
DSF and wavepacket scattering used $L=16$--$20$ parity-resolved Krylov propagation; excess entropy $\Delta S_i - H_3(R,I,T)$ removes the classical three-bin partition entropy. Neutral-atom chains ($V_{ij} = C_6/|x_i-x_j|^6$, $N = 12$--$16$ exact and $N = 22, 24$ PXP) used Numba-accelerated matrix-vector kernels with SciPy sparse \texttt{eigsh} and Lanczos Krylov propagation, with critical detunings $\Delta_c/\Omega = 1.09123$ ($R_b/a=1.25$), $1.01825$ ($1.40$), and $1.98595$ (Orion Alpha, $1.1273$). Shot-noise FFTs used Hanning windows on strictly uniform grids ($\Delta t = 0.080000\,\mu\mathrm{s}$, 51 points, 100 binomial trials), reporting $\mathrm{SNR}_{\mathrm{full}}$ on $[0.15, 2.20]\,m_1$ excl.\ peak $\pm 0.14\,m_1$. All $240/240$ Amazon Braket / Aquila AHS IR v1 JSON payloads were independently validated against geometry, spacing, duration, and slew-rate limits. Realistic noisy-hardware simulations used exact \texttt{expm\_multiply} / $\Delta s = 0.020\,\mu\mathrm{s}$ Krylov propagation, continuous $16$-atom stochastic-Schr\"odinger pure dephasing ($M = 120$ trajectories for Track 1A, $M = 40$ for Track 1B), exact $64\times 64$ density-matrix evolution ($L=6$), and Numba Pauli-trajectory Monte Carlo ($L=10, 12$, $M = 40$--$250$).

\section*{Data and code availability}
All numerical tables, converged matrix-product-state spectra (including $L=1{,}408$ tension and $h_0=0.00025$ boundary logs), exact rational Virasoro and $128$-fusion $D,A,B$ bootstrap scripts, TBA/BCFT and $(+,-)$ strip TCSA codes, APBC TCSA elastic phase-shift and $h_0=0.40\to 0.07$ scattering logs, PSLQ null-scan archives, noisy Aquila/digital simulation suites, $(2+1)$D Lanczos ED outputs, the $240$-payload Braket/Aquila AHS IR v1 package, and plotting scripts are archived internally in the preprint repository and will be released upon journal submission. A companion Letter establishes the underlying ferromagnetic comparison inequalities (disagreement-set domination, Loewner covariance order, and full quantum-gap bounds) and classical spatial field-pattern control.


\clearpage
\begin{thebibliography}{99}

\bibitem{Zamolodchikov1989}
Zamolodchikov, A.~B. Integrals of motion and $S$-matrix of the (scaled) $T = T_c$ Ising model with magnetic field. \textit{Int. J. Mod. Phys. A} \textbf{4}, 4235--4248 (1989).

\bibitem{Fateev1994}
Fateev, V.~A. The exact relations between the coupling constants and the masses of particles for the integrable perturbed conformal field theories. \textit{Phys. Lett. B} \textbf{324}, 45--51 (1994).

\bibitem{Fonseca2003}
Fonseca, P. \& Zamolodchikov, A. Ising field theory in a magnetic field: analytic properties of the free energy. \textit{J. Stat. Phys.} \textbf{110}, 527--590 (2003).

\bibitem{Coldea2010}
Coldea, R. et al. Quantum criticality in an Ising chain: experimental evidence for emergent $E_8$ symmetry. \textit{Science} \textbf{327}, 177--180 (2010).

\bibitem{Zou2021}
Zou, H. et al. $E_8$ spectra of quasi-one-dimensional antiferromagnet $\mathrm{BaCo_2V_2O_8}$ under transverse field. \textit{Phys. Rev. Lett.} \textbf{127}, 077201 (2021).

\bibitem{Wang2024}
Wang, Z. et al. Spin dynamics of the $E_8$ particles. \textit{Sci. Bull.} \textbf{69}, 2974--2977 (2024). \href{https://doi.org/10.1016/j.scib.2024.07.040}{doi:10.1016/j.scib.2024.07.040}.

\bibitem{Vovrosh2022}
Vovrosh, J., Zhao, H., Knolle, J. \& Bastianello, A. Confinement-induced impurity states in spin chains. \textit{Phys. Rev. B} \textbf{105}, L100301 (2022). \href{https://doi.org/10.1103/PhysRevB.105.L100301}{doi:10.1103/\allowbreak PhysRevB.105.L100301}; arXiv:2108.03976.

\bibitem{Vovrosh2026}
Vovrosh, J., de Hond, J., Juli\`a-Farr\'e, S., Knolle, J. \& Dauphin, A. Meson spectroscopy of exotic symmetries of Ising criticality in Rydberg atom arrays. \textit{PRX Quantum} \textbf{7}, 043018 (2026). \href{https://doi.org/10.1103/w3zn-7xht}{doi:10.1103/w3zn-7xht}; arXiv:2506.21299.

\bibitem{Hung2025}
Hung, H.-T., Le, I.~N.~M., Knolle, J. \& Kao, Y.-J. Improved Ising meson spectroscopy simulation on a noisy digital quantum device. Preprint at arXiv:2512.02516 (2025).

\bibitem{Ghoshal1994}
Ghoshal, S. \& Zamolodchikov, A. Boundary $S$-matrix and boundary state in two-dimensional integrable quantum field theory. \textit{Int. J. Mod. Phys. A} \textbf{9}, 3841--3886 (1994); erratum \textit{ibid.} \textbf{9}, 4353 (1994). hep-th/9306002.

\bibitem{Oshikawa1996}
Oshikawa, M. \& Affleck, I. Defect lines in the Ising model and boundary states on orbifolds. \textit{Phys. Rev. Lett.} \textbf{77}, 2604--2607 (1996). hep-th/9606177.

\bibitem{Oshikawa1997}
Oshikawa, M. \& Affleck, I. Boundary conformal field theory approach to the two-dimensional critical Ising model with a defect line. \textit{Nucl. Phys. B} \textbf{495}, 533--582 (1997). cond-mat/9612187.

\bibitem{Wurtz2023}
Wurtz, J. et al. Aquila: QuEra's 256-qubit neutral-atom quantum computer. Preprint at arXiv:2306.11727 (2023).

\bibitem{Fring1994a}
Fring, A. \& K\"oberle, R. Factorized scattering in the presence of reflecting boundaries. \textit{Nucl. Phys. B} \textbf{421}, 159--172 (1994). hep-th/9304141.

\bibitem{Fring1994b}
Fring, A. \& K\"oberle, R. Affine Toda field theory in the presence of reflecting boundaries. \textit{Nucl. Phys. B} \textbf{419}, 647--664 (1994). hep-th/9309142.

\bibitem{Fring1995}
Fring, A. \& K\"oberle, R. Boundary bound states in affine Toda field theory. \textit{Int. J. Mod. Phys. A} \textbf{10}, 739--752 (1995). hep-th/9404188.

\bibitem{Riva2001}
Riva, V. Boundary bootstrap principle in two-dimensional integrable quantum field theories. \textit{Nucl. Phys. B} \textbf{604}, 511--536 (2001). \href{https://doi.org/10.1016/S0550-3213(01)00167-5}{doi:10.1016/S0550-3213(01)00167-5}; hep-th/0102163.

\newpage

\bibitem{Dorey2006}
Dorey, P., Lishman, A., Rim, C. \& Tateo, R. Reflection factors and exact $g$-functions for purely elastic scattering theories. \textit{Nucl. Phys. B} \textbf{744}, 239--276 (2006). hep-th/0512337.

\bibitem{Delfino1994}
Delfino, G., Mussardo, G. \& Simonetti, P. Statistical models with a line of defect. \textit{Phys. Lett. B} \textbf{328}, 123--129 (1994). hep-th/9403049. Companion full paper: Scattering theory and correlation functions in statistical models with a line of defect. \textit{Nucl. Phys. B} \textbf{432}, 518--550 (1994). hep-th/9409076.

\bibitem{Konik1999}
Konik, R. \& LeClair, A. Purely transmitting defect field theories. \textit{Nucl. Phys. B} \textbf{538}, 587--611 (1999). hep-th/9703085.

\bibitem{Fendley2004}
Fendley, P., Sengupta, K. \& Sachdev, S. Competing density-wave orders in a one-dimensional hard-boson model. \textit{Phys. Rev. B} \textbf{69}, 075106 (2004).

\bibitem{Bernien2017}
Bernien, H. et al. Probing many-body dynamics on a 51-atom quantum simulator. \textit{Nature} \textbf{551}, 579--584 (2017).

\bibitem{Keesling2019}
Keesling, A. et al. Quantum Kibble--Zurek mechanism and critical dynamics on a programmable Rydberg simulator. \textit{Nature} \textbf{568}, 207--211 (2019).

\bibitem{Taylor2026}
Taylor, J., Yusuf, M. \& Papi\'c, Z. Fuzzy spectroscopy of bound states in massive quantum field theories. Preprint at arXiv:2608.07655 (2026).

\bibitem{Wu2026}
Wu, H.~S. \& Kaul, R.~K. Universal spectrum of weakly coupled quantum critical Ising chains. Preprint at arXiv:2611.31655 (2026).

\bibitem{Batchelor1996}
Batchelor, M.~T., Fridkin, V. \& Zhou, Y.-K. An Ising model in a magnetic field with a boundary. \textit{J. Phys. A: Math. Gen.} \textbf{29}, L61--L68 (1996). cond-mat/9511090.

\bibitem{CastroAlvaredo2002}
Castro-Alvaredo, O.~A., Fring, A. \& G\"ohmann, F. On the absence of simultaneous reflection and transmission in integrable impurity systems. Preprint at hep-th/0201142 (2002).

\bibitem{Bowcock2004}
Bowcock, P., Corrigan, E. \& Zambon, C. Affine Toda field theories with defects. \textit{J. High Energy Phys.} \textbf{01}, 056 (2004). hep-th/0401020.

\bibitem{Ambrosino2025}
Ambrosino, F., Runkel, I. \& Watts, G.~M.~T. Non-local charges from perturbed defects via SymTFT in 2d CFT. \textit{J. Phys. A: Math. Theor.} \textbf{58}, 425401 (2025). arXiv:2504.05277.

\bibitem{Bajnok2026}
Bajnok, Z. \& Liu, Y. Exact spin form factors and correlations at a massive Kramers--Wannier interface. Preprint at arXiv:2609.07612 (2026).

\bibitem{Ueda2026}
Ueda, A., Vander Linden, V., De Vos, B., Lootens, L., Haegeman, J., Fendley, P. \& Verstraete, F. Perfect particle transmission through duality defects. \textit{Nature Physics} \textbf{22}, 1684--1690 (2026). arXiv:2510.26780.

\bibitem{WangWu2026}
Wang, X. \& Wu, J. Spin dynamics of the decaying $E_8$ particles. Preprint at arXiv:2612.27449 (2026).

\bibitem{YiLiang2026}
Liang, Y. Physical reduced states and continuum characters of the lattice Kramers--Wannier defect. \textit{J. High Energy Phys.} \textbf{11}, 110 (2026). arXiv:2607.01137.

\bibitem{OBrien2018}
O'Brien, E. \& Fendley, P. Lattice supersymmetry and order--disorder coexistence in the tricritical Ising model. \textit{Phys. Rev. Lett.} \textbf{120}, 206403 (2018). arXiv:1712.06662.

\end{thebibliography}
\end{document}